\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx,booktabs,enumitem,longtable,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Uniform Multiplicity Domination for Determinant and Powering Orbit Closures},pdfauthor={David Ganz},pdfsubject={Mathematics: representation multiplicities and orbit closures}}
\setlist{nosep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\C}{\mathbb C}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\ol}[1]{\overline{#1}}
\title{Uniform Multiplicity Domination for\\ Determinant and Powering Orbit Closures}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Uniform Multiplicity Domination for Determinant and Powering Orbit Closures},pdfdisplaydoctitle=true}
\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We compare complete irreducible-representation multiplicities in coordinate rings of several orbit closures arising in algebraic complexity. For a fixed degree-$m$ form in at most $m^2$ variables, the size-$n$ determinant orbit closure dominates every multiplicity of its padded orbit closure once $n$ is at least a constant times $m^5$. For the unpadded comparison, $O(m^8)$ independent powers suffice. We also give explicit parameter bounds for families of padded forms using a uniform Hilbert-function estimate. All statements hold in every coefficient degree and for every partition over $\C$. The proofs build highest-weight functions with controlled widths, use explicit determinant realizations for small tails, and count independent functions in the remaining regime. Multiplicity domination concerns dimensions of isotypic multiplicity spaces and does not imply orbit containment or equality of their embedded subspaces.
\end{abstract}
\tableofcontents
\clearpage
\section{Introduction}\label{sec:intro}
The orbit closure of the determinant is a central object in geometric complexity theory. Comparing its coordinate ring with that of a padded form offers a representation-theoretic way to search for equations that separate them. One may ask first whether a representation occurs, and then whether its multiplicity is larger on one closure than on the other. These are numerical invariants of the coordinate rings. They can detect some separations, but equality of the numbers does not identify copies inside a fixed ambient isotypic component.

B\"urgisser, Ikenmeyer and Panova showed that occurrence obstructions do not suffice in a broad padded regime~\cite{BIP}. This paper develops full multiplicity comparisons, retaining every coefficient degree and partition. The conclusions apply to an arbitrary single fixed form with the stated degree and variable budget, including the permanent, and to selected unions of orbits. A second axis compares an unpadded form with sums of powers and with homogeneous matrix powering. The quantitative bounds come from explicitly constructed functions rather than from a dimension count of the ambient representation alone.

Let $V$ be a complex vector space of dimension $n^2$. Write $\Omega_n$ for the reduced affine closure of the $\GL(V)$ orbit of the determinant in $\Sym^n(V^*)$. For an affine $\GL(V)$-stable cone $X$, write $\C[X]_d$ for degree-$d$ polynomial functions on $X$, and $M_X(\lambda)$ for the multiplicity of the irreducible polynomial representation of highest weight $\lambda\vdash nd$ in this piece. The convention on duals is immaterial for the comparison once used consistently on both sides. Throughout, ``dominates'' means an inequality between these integer multiplicities for every $d$ and every $\lambda$; it does not mean a map between coordinate rings.

\begin{theorem}[Padded determinant comparison]\label{thm:packedmain}
There is an absolute constant $C$ such that, for every $m\ge1$, every degree-$m$ complex form $f$ in at most $r$ variables with $r\ge m^2$, every linear form $L$, and every $n\ge C r^{5/2}$, one has
\[
M_{\ol{\GL(V)\cdot(L^{n-m}f)}}(\lambda)\le M_{\Omega_n}(\lambda)
\]
in every coefficient degree and for every partition $\lambda$. In particular, $n\ge C m^5$ suffices when $r=m^2$.
\end{theorem}

\begin{theorem}[Unpadded powering comparison]\label{thm:poweringmain}
There is an absolute constant $C$ such that, for every degree-$m$ form $f$ in at most $m^2$ variables, a sum of $\lceil C m^8\rceil$ independent $m$th powers of linear forms has an orbit closure whose coordinate ring dominates all the corresponding multiplicities of the orbit closure of $f$. The same comparison applies to homogeneous matrix powering through diagonal specialization.
\end{theorem}

The proof proceeds through three generations of bounds. The first compares occurrence and then full multiplicities at a coarse polynomial padding. The second improves the determinant estimate and establishes an unpadded powers construction. The third combines a five-direction cutoff with shared menus of highest-weight functions to reach the exponents in Theorems~\ref{thm:packedmain} and~\ref{thm:poweringmain}. The successive lemmas are retained because they supply independent constructions and make the resource estimates visible.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=15mm and 20mm, every node/.style={draw,rounded corners,align=center,inner sep=5pt,font=\small}, >=Latex]
\node (occ) {Occurrence\\small tails};
\node (elem) [right=of occ] {Elementary full\\multiplicity bound};
\node (sharp) [right=of elem] {Short-basis\\improvement};
\node (packed) [below=of sharp] {Five-direction cutoff\\and packed columns};
\node (unp) [below=of elem] {Unpadded\\powers};
\node (shared) [below=of occ] {Shared residue\\menus};
\draw[->] (occ)--(elem);\draw[->] (elem)--(sharp);\draw[->] (sharp)--(packed);
\draw[->] (unp)--(shared);
\end{tikzpicture}
\caption{Dependencies among the constructions. Arrows indicate that a later comparison uses a proof component from an earlier one; they do not assert orbit containment.}
\end{figure}

\section{Conventions and comparison mechanism}\label{sec:setup}
The arguments use highest-weight functions on the ambient space of homogeneous forms. For a partition $\lambda$, evaluating such a function on a variety $X$ and then passing to the quotient by the ideal of $X$ determines its contribution to $M_X(\lambda)$. A family of linearly independent functions of the same highest weight after restriction to $X$ gives a lower bound on that multiplicity. Conversely, a parameterization of a competing orbit or union, together with a degree bound on its coefficient functions, bounds the dimension of its restricted highest-weight space. Matching a lower bound on the determinant or powering side with an upper bound on the padded or unpadded side is the recurring mechanism.

Write the tail of a partition as $\mu=(\lambda_2,\lambda_3,\ldots)$ and its area as $S=|\mu|$. The length of this tail is bounded by the number of transverse directions used by a padded form. Rectangular columns of $\mu$ serve as independently variable blocks. Their widths and heights determine both the degree of a highest-weight construction and the size of a determinant realizing it. The distinction between a coefficient degree, a determinant size, and a width budget is maintained throughout.

A coordinate-ring inequality must always be read on reduced affine closures. The orbit itself may fail to be closed; evaluating on a suitable family of orbit points and exhibiting a nonzero evaluation minor is sufficient to prove linear independence of restrictions on its closure. A single nonzero evaluation proves only that one function survives. Similarly, vanishing on the orbit extends to its closure. These elementary observations justify the evaluation arguments used below.

\section{The comparison in geometric complexity theory}\label{lit:context}

\subsection{From embeddings to equations}

Mulmuley and Sohoni~\cite{MS,LitMSII} proposed studying orbit closures associated with classes of computations and looking for explicit obstructions to embeddings. Three useful entry points are the account of the geometric and asymptotic issues by B\"urgisser, Landsberg, Manivel and Weyman~\cite{LitBLMW}, the geometric introduction of Landsberg~\cite{LitLsurvey}, and B\"urgisser's discussion of the specific representation coefficients in the permanent problem~\cite{LitBur}. We isolate here the implication of an embedding that will be tested throughout the paper.

For an $m$ by $m$ matrix of variables $x$, write
\[
     \mathrm{per}_m(x)=\sum_{\pi\in\mathfrak S_m}
                           \prod_{i=1}^m x_{i,\pi(i)}.
\]
An affine determinantal representation of size $n$ expresses this polynomial as the determinant of $A_0+\sum x_{ij}A_{ij}$ for constant $n$ by $n$ matrices. Homogenization in a new variable $t$ gives the identity
\[
             \det\left(tA_0+\sum_{i,j}x_{ij}A_{ij}\right)
                    =t^{n-m}\mathrm{per}_m(x).
\]
It holds first at $t\ne0$ by factoring $t$ from each row, hence everywhere. The left side is obtained by a linear substitution into the determinant. After adjoining unused variables so both sides are forms in $n^2$ variables, the substitution belongs to the endomorphism space of that variable space. The invertible endomorphisms are dense, so the left side belongs to the determinant orbit closure. The same conclusion holds for a limit of such representations. Conversely, dehomogenizing a limit at $t=1$ gives a limit of affine representations when $t$ is independent. These elementary implications explain the use of closures and the importance of the padding convention. If the linear factor already belongs to the essential variables of the form, setting it equal to one can discard information about the original form.

The determinant model also admits descriptions in terms of algebraic branching programs. Quantitative conversions between determinants and homogeneous branching programs are studied by Chatterjee, Kumar and Volk~\cite{LitCKV}. Here we need one very concrete direction. A path from a distinguished vertex back to itself can represent a product of linear forms in a determinant expansion. Keeping all such cycles through the same vertex prevents unwanted products of two disjoint cycles. The size of a representation made this way is controlled by the number of vertices after common parts of paths have been shared. This accounting matters in the argument for short tails of partitions.

\subsection{Orbit, closure and padding}

It is tempting to start with a stabilizer and decompose the regular functions on its homogeneous space. The restriction from the coordinate ring of an orbit closure to its dense orbit is indeed injective. The difficulty runs in the reverse direction. A regular function on the orbit may have no regular extension across the boundary. Kumar~\cite{LitKumar} proves nonnormality results for determinant and padded permanent orbit closures. B\"urgisser and Ikenmeyer~\cite{LitBI} study the relation between functions on orbits and their closures through fundamental invariants. These phenomena make it essential to specify which ring is used on each side of an inequality.

For example, a lower bound obtained by counting functions on the determinant orbit alone would give a lower bound on the larger of two spaces. This would be insufficient for the comparison here. We construct functions in the ambient polynomial ring and prove independence by restricting them to families of actual determinants. The functions therefore extend from the outset. Conversely, an upper bound for the competing variety may be obtained by pulling back to a parameter space, provided its image is dense in the variety being tested.

The geometry of divisibility by powers of linear forms was studied by Kadish and Landsberg~\cite{LitKL}. The parameterization $(L,f)\mapsto L^{n-m}f$ illustrates a distinction which will recur. Allowing $f$ to range over a vector space gives an entire padded locus. Allowing substitutions in one fixed $f$ gives a much smaller family in many degrees. An upper bound for the former applies to the latter, but it can lose the quantitative information needed to compare multiplicities. In particular, the substitution parameters for a fixed $f$ can be counted by the entries of a matrix of linear forms. Counting instead all coefficients of a degree-$m$ form in $m^2$ variables would start with $\binom{m^2+m-1}{m}$ independent parameters.

\subsection{The hierarchy of representation tests}

The ambient multiplicities are plethysm coefficients. Their computation is a substantial problem even before any restriction map is considered. See Fischer and Ikenmeyer~\cite{LitFI} on the complexity of positivity and evaluation, and Cheung, Ikenmeyer and Mkrtchyan~\cite{LitCIM} for the use of symmetrized tableaux in a specific plethysm comparison. In this paper we do not compute a plethysm decomposition. Instead we bound the ranks of restriction maps on selected highest-weight spaces.

Rectangular Kronecker coefficients enter the study of the determinant through its symmetries. Manivel~\cite{LitMan} studies their stabilization. Ikenmeyer and Panova~\cite{LitIP} exclude a class of lower bounds based on their vanishing. B\"urgisser, Ikenmeyer and Panova~\cite{BIP} then treat occurrence in the determinant \emph{closure}. The distinction between a symmetry calculation and an extension to the closure is important even for the assertion that one copy survives. The latter paper explicitly leaves open the use of full multiplicities. In the present argument a construction of one copy still plays a role. Once many independent functions have been built for a portion of a partition, multiplication by one nonvanishing function can provide the remaining weight without losing independence.

The passage from existence to a quantitative comparison cannot in general be obtained by logical implication. D\"orfler, Ikenmeyer and Panova~\cite{LitDIP} separate the two types of tests for the Chow variety and a secant variety of a Veronese embedding. Ikenmeyer and Kandasamy~\cite{LitIK} analyze the relation between the power-sum orbit and its closure to obtain a multiplicity obstruction for a product of variables. These examples make the sizes in a comparison part of the question. Increasing a secant order enlarges the cone and weakly increases every multiplicity in its coordinate ring. A successful obstruction at one order may disappear at a larger order even though a point still lies outside the larger cone.

A different quantitative question is to fix $m,n$ and a partition $\lambda$ and compare the two multiplicities along $j\lambda$ as $j$ grows. Alderliefste~\cite{MGDB} obtains asymptotics along fixed directions in an independent-padding range and studies degree bounds. The small-tail argument below draws on the trace method there. Our comparison takes $n$ sufficiently large as a function of $m$ and then allows the partition and the coefficient degree to vary simultaneously. A threshold in $j$ depending on the direction would not by itself control this range. Conversely our comparison gives no asymptotic formula for the ratio at a fixed direction.

\subsection{The unpadded test and a particular exterior form}

Gesmundo, Ikenmeyer and Panova~\cite{GIP} replace the determinant by the trace of a power of a matrix of variables. Their orbit occurrence result concerns a homogeneous comparison that avoids the long first row forced by padding. The power-sum secant gives a natural intermediate variety in this setting. Indeed a diagonal matrix with linear forms $\ell_i$ down its diagonal has trace of its $m$th power equal to $\sum_i\ell_i^m$. Passing to closures therefore embeds the secant into the corresponding trace-power closure, in a common space of variables. A lower bound on a multiplicity for the secant passes to the trace-power closure in the required direction.

The classical geometry of the Waring problem often asks when a secant fills the ambient space. For this question and its relation to interpolation at double points see Brambilla and Ottaviani~\cite{LitBO}. Here the ambient space can be far from filled. The distinction can be seen by following a single squarefree monomial
\[
                         p_m=x_1x_2\cdots x_m.
\]
Carlini, Catalisano and Geramita~\cite{LitCCG} compute the Waring rank of monomials. Ranestad and Schreyer~\cite{LitRS} treat finite apolar schemes, and Landsberg and Teitler~\cite{LitLT} give geometric methods for symmetric rank and border rank. For our purpose an elementary matrix bound is enough, and we give it to make the separation independent of exact rank formulas.

For a degree-$m$ form $f$, let $D_i(f)$ be the span of its partial derivatives of total order $i$. This is the image of a matrix whose entries are linear in the coefficients of $f$. For $f=\ell^m$ each such derivative is a multiple of $\ell^{m-i}$. Hence a sum of $s$ powers gives rank at most $s$, and the same inequality persists on the closure by the minors. For $p_m$, the derivatives indexed by $i$-element subsets are the distinct complementary squarefree monomials. The derivatives with a repeated index vanish. Consequently
\[
 \dim D_i(p_m)=\binom mi,\qquad
 \text{border Waring rank}(p_m)\ge
 \binom m{\lfloor m/2\rfloor}\ge\frac{2^m}{m+1}.
\]
For all sufficiently large $m$ this is greater than $\lceil C m^8\rceil$ for any fixed $C$. The unpadded comparison below, applied at its stated constant, therefore gives a family where the point is outside the secant and every numerical multiplicity inequality required by containment holds. A nonzero minor of size $s+1$ at $p_m$ even supplies a separating polynomial in coefficient degree $s+1$. The example locates precisely what survives after multiplicity comparison. The position of the kernel of restriction still carries geometric information.

\subsection{Other tests of determinantal complexity}

Several approaches study information different from the multiplicity of a representation. Landsberg, Manivel and Ressayre~\cite{LitLMR} use equations for hypersurfaces with degenerate duals. Landsberg and Ressayre~\cite{LitLR} impose symmetry conditions on determinantal representations themselves. Efremenko, Landsberg, Schenck and Weyman~\cite{LitELSW} analyze a limitation of shifted partial derivatives for the padded permanent. Each uses a feature of a polynomial or a representation of it that must be specified separately. For instance the linear substitution displaying a point of the determinant orbit closure need not respect any selected subgroup of its stabilizer. Likewise the dimensions of the derivative spaces in the preceding calculation are ranks of particular coefficient matrices, and cannot be read off merely by comparing multiplicities of the two graded coordinate rings. These distinctions explain why the results below leave room for equations and for lower bounds using more than the multiplicity inequalities.

\section{What a multiplicity comparison measures}\label{spaces:setup}

We first describe the linear algebra behind the comparison. Two questions are easy to confuse here. Does a polynomial vanish on a specified orbit closure? How many independent functions of its highest weight remain after restriction? The second question forgets the position of a subspace inside a fixed ambient vector space. We will calculate an example of the information lost in this step.

\subsection{Restriction in one degree}

Let $V$ be a complex vector space and let $G=\mathrm{GL}(V)$. We use the positive-weight convention, so points are forms in $W=\mathrm{Sym}^n(V^*)$ and degree-$d$ functions form the module
\[
 A_d=\mathrm{Sym}^d(\mathrm{Sym}^n V).
\]
Fix a basis, an upper triangular Borel subgroup, its unipotent radical $U$, and the diagonal torus. Write $L_\lambda$ for the polynomial irreducible of highest weight $\lambda$. For a partition of $nd$ with at most $\dim V$ parts put
\[
 H_\lambda=\mathrm{Hom}_G(L_\lambda,A_d),\qquad
 H_\lambda(X)=\mathrm{Hom}_G(L_\lambda,\mathbb C[X]_d)
\]
for any closed $G$-stable cone $X\subset W$. Choosing a nonzero highest-weight vector in $L_\lambda$ identifies $H_\lambda$ with the weight-$\lambda$ subspace of $A_d^U$. This identification takes an intertwining map to its value on the chosen vector. Injectivity follows because that vector generates $L_\lambda$. Surjectivity follows by decomposing into irreducibles, since each summand of type $\lambda$ contributes one such line and all other summands contribute zero. In particular the multiplicity is $\dim H_\lambda(X)$, even if $\dim L_\lambda$ is very large.

Restriction of functions is surjective from $A_d$ to $\mathbb C[X]_d$. Complete reducibility in characteristic zero gives the exact sequence
\begin{equation}\label{spaces:sequence}
 0\longrightarrow K_\lambda(X)\longrightarrow H_\lambda
 \longrightarrow H_\lambda(X)\longrightarrow0,\qquad
 K_\lambda(X)=\mathrm{Hom}_G(L_\lambda,I(X)_d).
\end{equation}
All the kernels live inside the \emph{same} space $H_\lambda$ as $X$ varies. Thus if $Z\subset X$ then $K_\lambda(X)\subset K_\lambda(Z)$, and consequently $M_Z(\lambda)\le M_X(\lambda)$. Conversely, inclusion of the kernels for every $d,\lambda$ implies containment. Indeed the direct sum decomposition gives inclusion of the homogeneous ideals, and the varieties are closed cones.

In any fixed degree and weight the two tests are
\begin{align}
 M_Z(\lambda)>M_X(\lambda)
 &\ \Longleftrightarrow\ \dim K_\lambda(X)>\dim K_\lambda(Z),
 \label{spaces:numerical}\\
 \exists\,F\in H_\lambda:\ F|_X=0,\ F|_Z\ne0
 &\ \Longleftrightarrow\ K_\lambda(X)\not\subseteq K_\lambda(Z).
 \label{spaces:embedded}
\end{align}
Here we use the highest-weight identification when evaluating $F$. The first condition implies the second. If $\dim H_\lambda=1$ the two are equivalent. As soon as there are two independent copies, lines of equal dimension in $H_\lambda$ can differ.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\begin{scope}
\draw[rounded corners,fill=blue!3,draw=blue!40!black] (0,0) rectangle (6.5,3.45);
\node[anchor=north west] at (.1,3.4) {$H_\lambda$};
\draw[very thick,blue!70!black] (.55,.55)--(5.95,2.65);
\fill[red!75!black] (3.25,1.6) circle (2.6pt);
\node[below] at (3.25,1.49) {$K_\lambda(Z)=0$};
\node[above,blue!70!black] at (4.65,2.27) {$K_\lambda(X)$};
\node at (3.25,-.39) {$M_Z=2,\quad M_X=1$};
\end{scope}
\begin{scope}[shift={(7.05,0)}]
\draw[rounded corners,fill=blue!3,draw=blue!40!black] (0,0) rectangle (6.5,3.45);
\node[anchor=north west] at (.1,3.4) {$H_\lambda$};
\draw[very thick,blue!70!black] (.55,.55)--(5.95,2.65);
\draw[very thick,dashed,red!75!black] (.55,2.65)--(5.95,.55);
\node[above,blue!70!black] at (4.95,2.4) {$K_\lambda(X)$};
\node[below,red!75!black] at (4.95,.82) {$K_\lambda(Z)$};
\fill (3.25,1.6) circle (1.6pt);
\node at (3.25,-.39) {$M_Z=1,\quad M_X=1$};
\end{scope}
\end{tikzpicture}
\caption{Two restrictions of a two-dimensional highest-weight space. On the left the dimensions alone force a separator. On the right every nonzero vector on the solid line gives a separator, although the multiplicities agree. The binary quartics below realize the second configuration inside a two-dimensional space of relative invariants.}
\label{spaces:fig}
\end{figure}

\subsection{How to certify a lower bound}

Let $x\in W$ and $X=\overline{Gx}$. Every substitution, including a singular one, takes $x$ to a point in $X$ by density of invertible matrices. The map
\[
 H_\lambda\longrightarrow \mathbb C[\mathrm{End}(V)],\qquad
 F\longmapsto\bigl(B\longmapsto F(x\circ B)\bigr)
\]
has kernel precisely $K_\lambda(X)$. One implication follows from the substitution observation, and the converse follows by restricting to invertible $B$. It suffices for a lower bound to evaluate on any collection of substitutions. For an upper bound one must justify that the chosen evaluations detect all surviving functions.

\begin{proposition}\label{spaces:evaluation}
For a closed $G$-stable cone $X$ the following numbers agree.
\begin{enumerate}
\item The multiplicity $M_X(\lambda)$.
\item The maximal size of a nonzero evaluation minor $\det(F_i(x_j))$, with $F_i\in H_\lambda$ and $x_j\in X$.
\item The dimension of the span in $H_\lambda^*$ of evaluation at points of any dense subset of $X$.
\end{enumerate}
\end{proposition}
\begin{proof}
The annihilator of the evaluation span is exactly $K_\lambda(X)$, since a polynomial zero on a dense subset is zero on $X$. Now use~\eqref{spaces:sequence}. A basis of evaluations can be selected from the spanning set. Choosing preimages of a dual basis in $H_\lambda$ gives an invertible evaluation matrix. Conversely an invertible matrix forces both the evaluations and the restricted functions to be independent.
\end{proof}

The points in this proposition may be obtained by varying a single structured family of matrices. Suppose the values on $x(z)$ are polynomials in auxiliary variables $z_1,\ldots,z_a$. Pairwise distinct leading monomials for a fixed monomial order prove independence. The largest leading monomial among terms with nonzero coefficient in a relation cannot cancel. A useful refinement writes the variables as $(u,z)$ and orders monomials only in $z$. If several functions have the same leading $z$-monomial, their leading coefficients in $\mathbb C[u]$ must be checked for independence to use this test. The argument works one group at a time, starting with the largest $z$-monomial. Merely finding a nonzero coefficient for each function proves occurrence and leaves their independence undecided.

\subsection{Two orbit closures with identical multiplicities in all degrees}

We give an example in the same category as the main comparison, namely affine orbit closures of individual forms. The classical binary quartic invariants are described in Dolgachev~\cite[Chapter 10]{SpacesDol}. We give the details of the orbit calculation to avoid any dependence on conventions for the discriminant.

Use the binomial normalization
\[
 f(x,y)=a x^4+4b x^3y+6c x^2y^2+4d xy^3+e y^4.
\]
In this subsection only, $d$ denotes a coefficient. Put
\begin{equation}\label{spaces:IJ}
 I=ae-4bd+3c^2,\qquad
 J=ace+2bcd-ad^2-b^2e-c^3 .
\end{equation}
Under substitution by a matrix $B\in\mathrm{GL}_2$, these transform by $\det(B)^4$ and $\det(B)^6$. Indeed the diagonal weights have these values, and interchanging $x,y$ preserves both polynomials. For the shear $x\mapsto x+s y$ the infinitesimal operator is
\[
             a\,\partial_b+2b\,\partial_c+3c\,\partial_d+4d\,\partial_e .
\]
Applying it to $I$ gives $4ad-4ad-12bc+12bc=0$. Applying it to $J$ gives
\[
 a(2cd-2be)+2b(ae+2bd-3c^2)
 +3c(2bc-2ad)+4d(ac-b^2)=0.
\]
In characteristic zero this proves invariance under the whole shear subgroup by differentiating along the subgroup at every parameter. These substitutions generate $\mathrm{GL}_2$.

For $\eta\in\mathbb C\setminus\{0,1/27\}$ take either square root of $\eta$ and put
\[
   f_\eta=4x^3y-xy^3-\sqrt{\eta}\,y^4,\qquad
   X_\eta=\overline{\mathrm{GL}_2 f_\eta},\qquad
   P_\eta=J^2-\eta I^3 .
\]
The values of $(I,J)$ at $f_\eta$ are $(1,\sqrt{\eta})$. Thus $P_\eta$ vanishes on $X_\eta$.

\begin{proposition}\label{spaces:quartic}
The ideal of $X_\eta$ is $(P_\eta)$. The graded coordinate rings of all these orbit closures are isomorphic as graded $\mathrm{GL}_2$-modules. For $\eta\ne\theta$ neither of $X_\eta,X_\theta$ contains the other.
\end{proposition}

\begin{proof}
We first verify irreducibility of $P_\eta$. Since it is homogeneous, its irreducible factors are homogeneous. Every factor is a relative invariant: the connected group $\mathrm{GL}_2$ preserves the finite set of lines spanned by its irreducible factors and hence fixes each line. A factor of coefficient degree $j$ transforms by $\det^{2j}$, as follows from scalar substitution and the description of the characters of $\mathrm{GL}_2$.

Restrict to the two-dimensional affine plane $a=c=0$, $b=1$. On this plane
\[
                I=-4d,\qquad J=-e,\qquad
                P_\eta=e^2+64\eta d^3 .
\]
The last polynomial is irreducible in $\mathbb C[d,e]$. Viewed as a monic quadratic in $e$, a root in $\mathbb C(d)$ would have a square with odd valuation at $d=0$. No factor of $P_\eta$ restricts to zero, and no positive-degree factor restricts to a nonzero constant. For the latter assertion apply the substitution $(x,y)\mapsto(t^{-1}x,t^3 y)$. It preserves the plane, fixes $b=1$, and sends $(d,e)$ to $(t^8d,t^{12}e)$. A degree-$j$ factor acquires the scalar $t^{4j}$. For $j>0$ this rules out a nonzero constant restriction. Irreducibility on the plane therefore gives irreducibility in all five coordinates.

The roots in $\mathbb P^1$ of $f_\eta$ consist of the point at infinity and the three roots of $4x^3-x-\sqrt{\eta}$. A repeated finite root would satisfy $12x^2=1$ and $\sqrt{\eta}=-2x/3$, giving $\eta=1/27$. Thus the projective stabilizer permutes four distinct points and is finite, since three images determine a projective transformation. The scalar matrices fixing the form constitute a finite group as well. The orbit has dimension four. Its closure is therefore the whole irreducible hypersurface defined by $P_\eta$.

Write $A=\mathbb C[a,b,c,d,e]$ and use $q$ for coefficient degree. Multiplication by $P_\eta$ gives an exact sequence of $\mathrm{GL}_2$-modules
\[
 0\longrightarrow A_{q-6}\otimes\det^{12}
 \xrightarrow{\ \cdot P_\eta\ } A_q
 \longrightarrow \mathbb C[X_\eta]_q\longrightarrow0
\]
with negative graded pieces interpreted as zero. The character of the quotient is independent of $\eta$ and complete reducibility proves the graded module assertion. Finally $P_\theta(f_\eta)=\eta-\theta$ separates the two closures in either order.
\end{proof}

In degree six the functions $I^3,J^2$ are independent on the ambient space, as is already visible on the affine plane in the proof. Both have weight $(12,12)$. On their span the kernel of restriction to $X_\eta$ is the line through $J^2-\eta I^3$. As $\eta$ varies, this line moves while its dimension stays fixed. This is the right-hand configuration of Figure~\ref{spaces:fig}. In higher degrees the principal ideal calculation simultaneously accounts for every multiple of the relation. The module isomorphism in the proposition does not have to intertwine the two quotient maps from $A$.

\subsection{Quantifiers in the comparison}

Suppose a bound $M_Z(\lambda)\le M_X(\lambda)$ holds in every degree and weight. Complete reducibility supplies a graded equivariant linear injection $\mathbb C[Z]\hookrightarrow\mathbb C[X]$ by choosing injections on the multiplicity spaces. Nothing in the construction ties choices in degrees $d$ and $e$ to the choice in degree $d+e$. In particular multiplication need not be respected. In the quartic example even equality of all the dimensions leaves the two quotient maps distinct.

There is a second, independent quantifier issue when the form varies. For a collection $\{Z_i\}_{i\in I}$ of closed stable cones, the closure $Z$ of their union satisfies
\[
        K_\lambda(Z)=\bigcap_{i\in I} K_\lambda(Z_i).
\]
Indeed a function vanishes on the union exactly when it vanishes on each member. If the kernels move, this intersection may have much smaller dimension than any single kernel. Already two of the quartics above yield zero intersection on the span of $I^3,J^2$. On the full ambient ring the union over infinitely many parameters is dense: a polynomial vanishing on all these hypersurfaces would be divisible by infinitely many pairwise nonassociate irreducibles. Consequently a bound uniform in the choice of one form does not automatically hold for a family of forms. A family estimate must control the span of the evaluations as both the substitution and the form vary. This is the role of the Hilbert-function hypothesis below.

\section{The trace range and the first padding threshold}\label{sec:earlyguide}
Before comparing full multiplicities, it is useful to isolate why a short partition tail cannot supply an obstruction at all. The initial occurrence argument has a stronger small-tail conclusion: when tail area $S$ does not exceed determinant size $n$, restriction to the determinant closure preserves the entire ambient multiplicity space. Its proof uses trace coordinates, not a direct estimate of a Kronecker or plethysm coefficient.

\subsection{Tail area and the padding variable}
Take $L^{n-m}f$ with $f$ using at most $r$ transverse directions. A highest-weight polynomial of weight $\lambda$ is obtained by alternating polarized slots down columns of its Young diagram. A column longer than $r+1$ vanishes after substitution into this padded form, so $\lambda$ has at most $r+1$ parts whenever its restriction survives. Moreover, each coefficient-degree-$d$ evaluation supplies $d(n-m)$ copies of the padding direction. They must occupy distinct positions in the first row of a nonzero alternation. Therefore
\begin{equation}\label{eq:tail-bound}
 S=nd-\lambda_1\le md.
\end{equation}
The inequality is independent of the ratio $d/n$. This matters because the intended comparison covers every coefficient degree, including those much larger than the matrix size. One cannot first bound $d$ and then appeal to a finite list of partitions.

A related normalization occurs repeatedly. After restricting to $r+1$ relevant coordinates, a general linear change sends the padding form $L$ to the first coordinate $t$ whenever its $t$ coefficient is nonzero; an upper-triangular shear removes its remaining transverse component. Density of such changes permits calculations on $t^{n-m}F(t,y)$, where $F$ ranges through the appropriate orbit family. The leading coefficient of $t^n$ then records how many coefficient factors avoid transverse variables. Its power may be divided from a restricted polynomial when estimating its dimension, and multiplied back later when completing a highest weight. These two operations serve different purposes and should not be conflated.

\subsection{Why traces span the small-tail coefficient algebra}
Evaluate on the determinant family
\[
 \det(tI+y_1X_1+\cdots+y_rX_r).
\]
By Newton identities, coefficients of the determinant of $tI+A$ are related by a weight-preserving triangular transformation to the trace functions $\operatorname{tr}(A^j)$ for $1\le j\le n$. The transformation is invertible in characteristic zero: at weight $j$, its diagonal scalar is a nonzero multiple of $j$. Thus a relation among determinant coefficients of total transverse weight $S\le n$ would produce a relation among trace monomials of the same weight.

To see that the trace monomials are independent, polarize each occurrence of the matrices $X_i$ separately. After polarization there are $S$ distinct matrix placeholders $A_1,\ldots,A_S$. A product of traces corresponds to a permutation of these placeholders: each cycle records one trace, with the factors read cyclically along it. For example, at weight three the cycle types yield
\[
 \operatorname{tr}(A_1)\operatorname{tr}(A_2)\operatorname{tr}(A_3),\quad
 \operatorname{tr}(A_1A_2)\operatorname{tr}(A_3),\quad
 \operatorname{tr}(A_1A_2A_3),
\]
with the distinct placements and cyclic orders supplied by polarization. Their color multiplicities recover the original unpolarized trace monomials. Different monomials therefore occupy disjoint collections of permutation contractions.

The contractions themselves are independent when $S\le n$. Assign to the $a$th placeholder a matrix unit $E_{a,\pi(a)}$ for a chosen permutation $\pi\in\mathfrak S_S$. The product of matrix entries along a contraction is nonzero only when the contraction follows the directed edges of $\pi$ at every vertex; in that case its value is one. This evaluation separates the contractions. Hence the determinant coefficients in transverse weight at most $n$ satisfy no additional relation, giving the full ambient multiplicity assertion. The matrix-unit test also explains the sharp role of $S\le n$: all $S$ placeholders require distinct matrix indices.

\subsection{The quadratic-weight block and its labeling invariant}
For tails beyond the trace range, the occurrence proof constructs a nonzero highest-weight function in blocks of area between $80r^2$ and $161r^2$. Let $\nu$ be one such partition with at most $r$ rows. Rows of length at least $20r$ are called long. Each short positive row is assigned a label with a distinct target count between $21r$ and $22r$; boxes added to that label come from one long row. The total number of boxes used by all short labels is at most $22r^2$, so long rows retain at least $58r^2$ boxes. This numerical reserve is the key invariant of the greedy labeling: it prevents a short-row correction from exhausting the supply needed for the remaining distinct labels.

Each remaining long row of length $b\ge20r$ is split into two labels with distinct counts $c$ and $b-c$, both at least $r$. There are $b-2r+1$ possible choices for $c$. At most $4r+1$ violate equality or collide with a previously used count, so a permissible choice remains. Give the boxes above the first row of $\nu$ fresh top-row labels in groups of at most $r-1$. The number $D$ of labels satisfies
\begin{equation}\label{eq:block-degree}
 D\le 2r+\left\lceil\frac{\nu_1}{r-1}\right\rceil\le\frac{3|\nu|}{r}.
\end{equation}
A label has one prescribed transverse monomial $M_u$, of degree equal to its number $\beta_u$ of lower boxes. The $\beta_u$ are distinct for lower-diagram labels. This distinctness will force each coefficient monomial to occupy exactly its intended label when the highest-weight polynomial is evaluated.

The test form has shape $t^n+\sum_u z_u t^{n-\beta_u}M_u$. In the coefficient of $\prod_uz_u$, every singleton column receives $t$. A term with transverse degree $\beta_u$ can fit only in a label with at least that many nonsingleton positions; top-row labels have fewer than $r$. Ordering the remaining labels by their distinct capacities forces the assignment from largest to smallest. Within a short row, its variable cannot occur in a borrowed long-row position because those borrowed positions lie in columns too short to reach the short row. Every surviving permutation therefore uses the row order in each alternating column. There is at least one surviving term, and all have the same sign. This gives noncancellation without estimating a character sum.

These test forms lie on the determinant closure by a direct cycle matrix. Put $t$ on every diagonal entry and make directed cycles of lengths $\beta_u$ meeting at one central vertex and otherwise disjoint. Label the product around cycle $u$ by the signed monomial $z_uM_u$. A determinant permutation can use at most one nontrivial cycle, since distinct cycles meet at the central vertex. The expansion is exactly the desired sum, with spare diagonal vertices contributing powers of $t$. The vertex count is $1+\sum_u(\beta_u-1)\le|\nu|\le n$. This is an explicit realization, not an appeal to universality of determinants.

\subsection{Assembling arbitrary large tails}
Given $S>n$, group the columns of the tail greedily, ending a group when its area first reaches $80r^2$. Since each new column has at most $r$ boxes, the completed group has area below $81r^2$; attach a final remainder to the last group, keeping every block below $161r^2$. Construct one nonzero highest-weight function per block and multiply them. The determinant closure is irreducible, so its coordinate ring is a domain and the product remains nonzero. By \eqref{eq:block-degree}, total coefficient degree is at most $3S/r$. Under the occurrence hypothesis $3S\le rd$, this does not exceed $d$. A power of the leading coefficient of $t^n$ supplies the remaining degree and changes only the first row. The resulting function has exactly the target weight. The argument establishes occurrence; it does not yet compare multiplicities. That distinction motivates the independent-function constructions in the next sections.

\section{Occurrence in the full determinant closure when the determinant size grows quartically}\label{sec:repweights}

Over $\mathbb C$ let $\Omega_n$ be the affine orbit closure of the determinant of size $n$ under all linear changes of its $n^2$ variables. We label polynomial representations on the coordinate ring using positive weights, so its degree-$d$ piece is a quotient of $\operatorname{Sym}^d(\operatorname{Sym}^n V)$ with $\dim V=n^2$. For a partition $\lambda$ of $nd$ write $\mu=(\lambda_2,\lambda_3,\dots)$ and $S=|\mu|$.

\begin{theorem}\label{thm:repweights}
Let $r\ge2$ and $n\ge161r^2$. Suppose $\lambda$ has at most $r+1$ parts.

\begin{itemize}
\item If $S\le n$, the determinant closure has the entire ambient multiplicity of $\lambda$.
\item If $S>n$ and $3S\le rd$, then $\lambda$ occurs on the determinant closure, even without assuming ambient occurrence.
\end{itemize}
\end{theorem}

Consequently for $m\ge3$ and $n\ge161m^4$, every irreducible representation occurring in the coordinate ring of the orbit closure of \textbf{any} form $L^{n-m}f$ with $f$ of degree $m$ using at most $m^2$ variables and $L$ linear also occurs on $\Omega_n$, in the same degree. The padding variable may be independent or internal. In particular this applies to the permanent. For the permanent of sizes one or two padded to any larger degree the inclusion is immediate by an actual determinant representation.

\href{https://arxiv.org/abs/1604.06431}{Bürgisser, Ikenmeyer and Panova, Theorem 1.4} already treated occurrence in the full closure for internal padding at $n\ge m^{25}$. Their tableau method is the starting point. The small-tail argument below is the trace stable range, as in \href{https://hexagonmath.org/pdf/2612.00479v1}{Multiplicity gaps and degree bounds, Section 11}. The main construction here assigns distinct transverse degrees to entire rows at once. It handles all parities together and uses only linearly many coefficient slots per block of quadratic weight. This statement concerns occurrence. Except in the small-tail range it does not compare multiplicities or individual equations.

\subsection{Why these weights suffice}\label{sec:repweights-1}

Forms with at most $m^2+1$ essential variables have only partitions with at most that many rows in their orbit-closure coordinate rings. Indeed a highest-weight polynomial is a linear combination of products of flag minors on polarized slots, alternating in each column. With too few variables the longest column vanishes under every substitution. Also an evaluation on $L^{n-m}f$ expands into terms with $d(n-m)$ identical vectors $L$. A nonzero term requires separate columns for these, giving $\lambda_1\ge d(n-m)$. Thus $S\le md$. Take $r=m^2$ and apply the theorem. Here highest-weight vectors lift from the quotient by complete reducibility. The column description follows by applying Young symmetrizers to tensor powers and symmetrizing within and between the $d$ groups of size $n$.

\subsection{Small tails}\label{sec:repweights-2}

Take coordinates $t,y_1,\ldots,y_r$. Every polynomial of the weight in question only uses coefficients of monomials in these variables. On setting the leading coefficient of $t^n$ to one, a homogeneous polynomial of coefficient degree $d$ remains nonzero if it was nonzero, since the missing exponent is uniquely determined. Give the coefficient of $t^{n-j}y^\alpha$, $|\alpha|=j$, weight $j$. The resulting polynomial has weighted degree $S$.

Evaluate on
\[
           \det(tI+\sum_i y_i X_i)
\]
for arbitrary $n$ by $n$ matrices $X_i$. These polynomials belong to $\Omega_n$ since linear substitutions are limits of invertible ones. Newton identities give an invertible weight-preserving triangular change from coefficients of the determinant to coefficients of
\[
             \operatorname{tr}\big((\sum_i y_i X_i)^j\big),
                \qquad 1\le j\le n.
\]
Here the change is performed on formal coefficient variables before evaluation. In weighted degree $S\le n$ the trace monomials are independent. To see this polarize the occurrences of every $X_i$ separately to obtain $S$ distinct matrices. Different trace monomials of the same multidegree give disjoint sums of permutation contractions. A permutation recovers the multiset of color multiplicities on its cycles, which specifies the trace monomial. Coefficients are positive integers. The contractions are independent, since assigning matrix units $E_{a,\pi(a)}$ at the positions $1\le a\le S$ detects exactly the contraction following the cycles of $\pi$. This proves the first assertion, including the trivial case $S=0$.

\subsection{A block of quadratic weight}\label{sec:repweights-3}

Consider a partition $\nu$ with at most $r$ positive parts and
\[
                 80r^2\le W=|\nu|\le161r^2.
\]
We will realize it as the tail of a highest weight on $\Omega_n$ at some degree $D\le3W/r$. Use the diagram of $\nu$ below the top row. The following labeling of its boxes is useful.

\begin{itemize}
\item Every label occurs a distinct number $\beta$ of times, with $\beta\ge r$. There are at most $2r$ labels.
\item In the first $h$ rows, where $\nu_i\ge20r$ precisely for $i\le h$, each label occupies boxes in at most one such row. For $j>h$ each positive row $j$ is assigned its own label. All occurrences of that label outside row $j$ are in columns of height at most $h$ in $\nu$.
\end{itemize}

Indeed, $h\ge1$. Give the short positive rows distinct target counts in the interval $[21r,22r]$. For row $j$ augment its label by $\beta-\nu_j$ boxes from a single long row, always retaining at least $20r$ boxes in that row. Use the rightmost unused boxes. Note that the total space used by short labels, \textbf{including} their short rows, is at most $22r^2$. Thus the long rows together still have at least $58r^2$ boxes and some has at least $58r$. The boxes taken lie beyond all short rows. Finally split the remaining length $b\ge20r$ of each long row into two new labels with distinct counts $c,b-c\ge r$ avoiding every count used so far. Of the $b-2r+1$ choices at most $4r+1$ are forbidden by previous counts or equality. This proves the labeling claim.

Put one new top-row box above every column of $\nu$. Partition these $\nu_1$ boxes into groups of size at most $r-1$, using $\lceil\nu_1/(r-1)\rceil$ fresh labels, one per group. The total number $D$ of labels is at most
\[
             2r+\lceil\nu_1/(r-1)\rceil\le 3W/r.
\]
Extend each label to $n$ copies by appending singleton columns on the right, which is possible since every count is at most $W\le n$. This gives shape $(Dn-W,\nu)$.

\subsection{Noncancellation}\label{sec:repweights-4}

For each column take the alternating tensor of the first basis vectors up to its height, in top-to-bottom order. Group boxes by label and contract against $D$ copies of the same symmetric $n$-tensor. The result is a highest-weight polynomial of the displayed shape if nonzero. Indeed the alternating tensor on an initial segment is fixed by the upper unitriangular group and has the indicated diagonal weight.

For every lower-diagram label $u$ put $M_u=\prod y_i$, taking one factor for each of its boxes in row $i$ of $\nu$, and write $\beta_u=\deg M_u$. Test on
\[
             t^n+\sum_u z_u t^{n-\beta_u} M_u .
\]
Consider the coefficient of $\prod_u z_u$. The singleton columns can only receive $t$. A term with transverse degree $\beta_u$ can therefore be assigned only to a label with at least $\beta_u$ boxes in nonsingleton columns. The top-row labels all have fewer than $r$. The other capacities are the distinct $\beta_u$ themselves, so all assignments are forced by decreasing size. The top-row labels receive pure $t$.

For a short row $j$ all occurrences of $y_j$ in its assigned monomial must go to its own row boxes, since the added positions are in columns too short to use $y_j$. The remaining positions of this label all belong to one long row and carry its variable. The labels confined to a single long row also receive precisely its variable. Thus each contributing term uses the row order in every column. There is a contribution and none has negative sign, proving nonvanishing.

These test polynomials are determinants. Use a matrix with $t$ on the diagonal and directed cycles of lengths $\beta_u$ sharing one central vertex and otherwise disjoint. Give each cycle edge a linear entry so that the signed product around the cycle is $z_uM_u$. This uses $1+\sum_u(\beta_u-1)\le W\le n$ vertices, and extra vertices carry diagonal entries only. A permutation contributing to the determinant uses at most one of the cycles. Its expansion gives the claimed form. Thus the highest weight occurs on $\Omega_n$.

\subsection{Assembly}\label{sec:repweights-5}

For $S>n$ group columns of $\mu$ greedily, finishing a group when its area first reaches $80r^2$. Each column has height at most $r$. Attach any final remainder to the last completed group. Every group then has area between $80r^2$ and $161r^2$, and the group partitions sum rowwise to $\mu$. Multiply the highest-weight polynomials just constructed. Since $\Omega_n$ is irreducible their product is nonzero on it. Its degree is at most $3S/r\le d$. Multiply by the required power of the leading coefficient of $t^n$ to reach degree $d$, changing only the first row. This proves the second assertion.

The proof is uniform in the coefficient degree. In particular no upper bound on a hypothetical occurrence witness degree is required.

\section{A worked multiplicity budget at coarse padding}\label{sec:budgetguide}
The occurrence construction supplies one surviving highest-weight function. A full multiplicity comparison requires many functions of exactly the same weight. The elementary comparison answers this by splitting the partition tail into a rectangular part that carries algebraic independence and a residual part that carries only nonvanishing. The distinction permits a simple count independent of coefficient degree. This section spells out the two sides of that count before the detailed proof in Section~\ref{sec:repmultiplicity}.

\subsection{An upper bound with the leading coefficient removed}
Let $p=L^{n-m}f$ use at most $r+1$ relevant directions, with $r$ transverse to $L$. On the dense set where $L$ has nonzero first coordinate, normalize it to $t$. Restrict any highest-weight polynomial of weight $\lambda$ to the orbit parameterization
\begin{equation}\label{eq:orbit-eval}
 p\bigl(tv_0+y_1v_1+\cdots+y_rv_r\bigr),
\end{equation}
where each $v_i$ has $r+1$ scalar coordinates. Since the weight on $v_i$ for $i\ge1$ is $\lambda_{i+1}$, total transverse weight is $S=nd-\lambda_1$. Every coefficient monomial of that weight contains at most $S$ factors other than the coefficient of $t^n$. Thus every restricted function has the common factor $p(v_0)^{\max(0,d-S)}$. Dividing by it is a linear injection on the span of evaluations, because $p(v_0)$ is a nonzero polynomial. The residual degree in $v_0$ is at most $nS$, while each transverse $v_i$ has degree at most $S$.

Counting exponent vectors in the $r+1$ entries of $v_0$ and the $r(r+1)$ entries of the other vectors gives
\begin{equation}\label{eq:coarse-upper}
 M_Z(\lambda)\le (nS+1)^{r+1}(S+1)^{r(r+1)}
 \le(S+1)^{(r+1)(r+2)}.
\end{equation}
The second inequality uses $n\le S$ in the large-tail regime. The point of removing the factor is visible in \eqref{eq:coarse-upper}: an uncorrected count would depend on $d$ through the exponent of $p(v_0)$, and no fixed number of determinant test functions could dominate it uniformly as $d$ tends to infinity with $S$ held fixed.

\subsection{Rectangular functions in one coordinate algebra}
Choose a column height $h$ and $K=8r^2$ distinct even widths $k_j=16m+2j$. An alternating-column construction on $h+1$ copies of an input form produces a highest-weight polynomial $Q_j$ with tail the $h\times k_j$ rectangle. Its coefficient degree is $h+1$. To verify all $Q_j$ within one coordinate algebra, consider the determinant family
\[
 t^n+\sum_{i=1}^h\sum_{j=1}^{K}z_{ij}t^{n-k_j}y_i^{k_j}.
\]
It comes from a matrix with diagonal $t$ and one directed cycle per displayed nonleading monomial. All cycles share one central vertex and are otherwise disjoint, so a determinant permutation can choose at most one cycle. The vertex count is at most $1+hK\max_j k_j\le1+160r^5$, inside the coarse hypothesis on $n$.

There is a triangular dependence of $Q_j$ on the coefficient coordinates $z_{ij}$. A label in $Q_j$ has only $k_j$ nonsingleton positions, so no term of transverse degree larger than $k_j$ can enter. The coefficient of $\prod_{i=1}^h z_{ij}$ is nonzero: each $y_i$ must occupy its own row boxes, and because $k_j$ is even all contributing column signs agree. Therefore $Q_j$ is a nonconstant polynomial in the new coordinate group $(z_{1j},\ldots,z_{hj})$ over the field generated by earlier groups. Inductively the $K$ functions are algebraically independent. This is stronger than pairwise linear independence, since it makes every distinct monomial in the $Q_j$ independent on the same determinant family.

\subsection{Synchronizing widths and degrees}
Let $c_h$ be the number of columns of tail height $h$. Since $S=\sum_{h=1}^{r}h c_h\le r^2\max_h c_h$, some height has $c_h\ge S/r^2$. At this height choose exponent vectors $0\le b_j\le\lfloor S^{1/4}\rfloor$. Their rectangular widths obey
\begin{equation}\label{eq:width-budget}
 B=\sum_j b_j k_j\le160r^4S^{1/4}\le \frac{S}{2r^2}
\end{equation}
when $S>(16r)^8$. Their total coefficient degrees obey $(h+1)\sum_j b_j\le d/8$ under the same hypotheses. Hence every chosen rectangular monomial fits in less than half the available columns of height $h$ and uses only a small fraction of degree $d$.

There are more than $S^{2r^2}$ exponent vectors. Width $B$ has at most $S+1$ possible values, so one width class contains more than $S^{2r^2}/(S+1)$ independent monomials. The chosen monomials may have different coefficient degrees. Multiply each by an appropriate power of the leading coefficient of $t^n$ to make all degrees equal; it equals one on the determinant test family, so independence is unchanged. Now all functions in the chosen class have both the same degree and the same rectangular tail. This synchronization is essential: multiplicity is the dimension of a single highest-weight space, and functions in different weights cannot be counted together.

Remove these $B$ columns from the target tail. The residual tail has area at least $S/2$ and can be realized by the earlier occurrence block at degree at most $3S/r\le3d/16$. Multiply each independent rectangular function by that one fixed nonzero residual function and by a common leading-coefficient power to reach degree $d$. The determinant closure is irreducible, so its coordinate ring is a domain; multiplication by a nonzero function preserves linear independence. The lower bound is
\[
 M_{\Omega_n}(\lambda)>\frac{S^{2r^2}}{S+1},
\]
which exceeds \eqref{eq:coarse-upper} for $r\ge16$. The entire argument is uniform in $d$. Its large numerical padding is later reduced by choosing shorter rectangular generators and then by packing many independent choices into one highest-weight function.

\section{No multiplicity obstructions for a single padded orbit at sufficiently large polynomial padding}\label{sec:repmultiplicity}

Work over $\mathbb C$. Let $\Omega_n$ be the affine orbit closure of the determinant of size $n$ in $\operatorname{Sym}^n V^*$, with $\dim V=n^2$. Let $Z$ be the affine orbit closure of a \textbf{fixed} form $L^{n-m}f$, where $L$ is linear and $f$ is homogeneous of degree $m$ and uses at most $r$ variables. Use polynomial weights on the coordinate rings. Write $M_Y(\lambda)$ for the multiplicity of the irreducible polynomial representation of highest weight $\lambda\vdash nd$ in $\mathbb C[Y]_d$.

\begin{theorem}\label{thm:repmultiplicity}
Suppose $m\ge1$, $r\ge16m$ and $n\ge (16r)^8$. Then in all coefficient degrees and at all partitions,
\[
                         M_Z(\lambda)\le M_{\Omega_n}(\lambda).
\]
In fact whenever $M_Z(\lambda)>0$ and $S=nd-\lambda_1>n$ the inequality is strict. For $S\le n$ the determinant multiplicity equals the ambient multiplicity.
\end{theorem}

In particular take $r=m^2$ for $m\ge16$. The full multiplicity test in the padded permanent versus determinant problem cannot prove a superpolynomial lower bound, whether padding is internal or independent. A single polynomial bound on the determinant size suffices for all coefficient degrees, including degrees arbitrarily large compared with the matrix size. The statement for general $m$ follows with $r=\max(16m,m^2)$.

This comparison does \textbf{not} imply orbit containment. Even when two multiplicities agree, the corresponding kernels in the ambient multiplicity space can differ. Nor does the argument compare with a union of orbits of varying $f$.

\href{https://arxiv.org/abs/1604.06431}{Bürgisser, Ikenmeyer and Panova} treated occurrence in the full orbit closure and left multiplicities open. See also \href{https://hexagonmath.org/pdf/2612.00479v1}{Multiplicity gaps and degree bounds} on multiplicity comparisons for particular directions, degree ranges and padding conventions. The argument here uses the \hyperref[sec:repweights]{quadratic-weight construction and trace calculation}. The additional observation is that on some \textbf{single} column height there is room to fit many algebraically independent functions of different widths. Matching total width then multiplying by a single nonzero vector for the residual shape yields a simultaneous lower bound for arbitrary shapes.

\subsection{The upper bound}\label{sec:repmultiplicity-1}

We may assume $M_Z(\lambda)>0$. By the column argument in \hyperref[sec:repweights]{the occurrence proof}, the tail $\mu=(\lambda_2,\lambda_3,\ldots)$ has height at most $r$ and area $S\le md$. If $S\le n$, the trace calculation there gives the conclusion. Henceforth $S>n$.

Use the first $r+1$ coordinates $t,y_1,\ldots,y_r$. A highest-weight polynomial of weight $\lambda$ only uses coefficient variables supported in these coordinates, as follows from its diagonal weight. The form defining $Z$ uses at most $r+1$ variables including $L$. Call that form $p$. A highest-weight polynomial restricted to $Z$ is determined by its values on
\[
                  p(t v_0+\sum_{i=1}^r y_i v_i)
\]
where each $v_i$ is a vector of $r+1$ scalar variables. Indeed every orbit element after setting the other coordinates to zero has this shape, and the orbit is dense. The evaluation has degree $\lambda_{i+1}$ in each $v_i$, including $\lambda_1$ in $v_0$.

Every coefficient monomial of weighted tail degree $S$ contains at most $S$ factors other than the leading coefficient. All evaluations thus share the nonzero factor $p(v_0)^{\max(0,d-S)}$. After dividing these polynomials by that factor the degree in $v_0$ is at most $nS$ regardless of $d$. Counting possible exponents separately now gives
\[
             M_Z(\lambda)
             \le (nS+1)^{r+1}(S+1)^{r(r+1)}
             \le (S+1)^{(r+1)(r+2)}.                         \tag{A1}
\]
Here and throughout multiplicity equals highest-weight space dimension, and highest-weight vectors in a quotient lift by complete reducibility. The common factor removal is important since $d$ has no upper bound in terms of $S$.

\subsection{Many rectangular tails in one algebra}\label{sec:repmultiplicity-2}

Fix any height $1\le h\le r$. Set $K=8r^2$ and
\[
                  k_j=16m+2j,\qquad 1\le j\le K .
\]
For every $j$ we will construct a polynomial $Q_j$ of degree $h+1$ on forms, with highest weight
\[
                  ((h+1)n-hk_j,k_j,\ldots,k_j)
\]
where $k_j$ occurs $h$ times. On the determinant closure all $K$ functions will be algebraically independent.

Take $k_j$ columns of height $h+1$, assigning label $i$ to row $i$ for $i=0,\ldots,h$. Append singleton columns on the right, using $n-k_j$ copies of each label. As in the \hyperref[sec:repweights]{occurrence proof}, alternate in each column on the initial basis vectors and group positions by label to pair against $h+1$ copies of the input form. This gives $Q_j$, of the indicated highest weight once nonvanishing is shown.

Consider the family
\[
                 t^n+\sum_{i=1}^{h}\sum_{j=1}^K z_{ij}t^{n-k_j}y_i^{k_j}.
\]
It belongs to $\Omega_n$. Indeed the cycles with a common central vertex as in the occurrence proof use at most $1+h K\max_j k_j\le1+160r^5\le n$ vertices. That is, put $t$ on the diagonal, and for each summand add a directed cycle of length $k_j$ with edges labeled by $y_i$, one carrying also a signed scalar. The cycles are otherwise vertex-disjoint, so the determinant has just the terms indicated.

Each label of $Q_j$ has capacity $k_j$ outside singleton columns. Terms with larger $k$ cannot appear. Moreover the coefficient of $\prod_{i=1}^h z_{ij}$ is nonzero. Select one pure leading term and one displayed term for each of the $h$ variables with exponent $k_j$. Each assignment requires the same permutation in every nonsingleton column, since the $k_j$ copies of each $y_i$ must all be in those columns. As $k_j$ is even every sign is positive, and symmetric pairing only adds positive factors. Thus the restriction of $Q_j$ depends nontrivially on a fresh set of variables unavailable to the earlier $Q$'s. Induction gives algebraic independence. More precisely, at each step a nonconstant polynomial in the fresh variables is transcendental over the field of rational functions in the earlier variables.

\subsection{Matching widths}\label{sec:repmultiplicity-3}

Some height $h$ occurs in at least $S/r^2$ columns of $\mu$, since
\[
 S=\sum_{i=1}^r i c_i\le r^2\max_i c_i
\]
for column counts $c_i$. Use this $h$ for the \hyperref[sec:repmultiplicity-2]{rectangular-function construction}. For each vector of exponents $0\le b_j\le\lfloor S^{1/4}\rfloor$ take the monomial $\prod_j Q_j^{b_j}$. Its tail is a rectangle of height $h$ and width
\[
            B=\sum_j b_j k_j
              \le 160r^4 S^{1/4}\le S/(2r^2),
\]
using $S>(16r)^8$. Its total coefficient degree is
\[
                (h+1)\sum_j b_j\le hB/(8m)\le d/8 .
\]
There are more than $S^{2r^2}$ monomials, and at most $S+1$ widths. Choose a common width with more than $S^{2r^2}/(S+1)$ monomials. We need not fix their degrees, since multiplication by a power of the leading coefficient makes all degrees equal to the largest of them, say $D$. The resulting functions remain independent on the displayed family because the leading coefficient there is one. They have the same highest weight.

Remove $B$ columns of height $h$ from $\mu$ to obtain a partition of area $S'=S-hB\ge S/2$. The \hyperref[sec:repweights]{block construction} realizes this residual tail by a single highest-weight polynomial nonzero on $\Omega_n$ at degree
\[
                      D'\le3 S'/r\le3d/16.
\]
Indeed $S'\ge80r^2$, so one may form complete groups of columns exactly as in that proof, even if $S'\le n$.

Multiply all normalized monomials by this one polynomial and then by the leading coefficient to power $d-D-D'$. They remain independent because the coordinate ring of the irreducible variety $\Omega_n$ is an integral domain and both multipliers are nonzero there. The new functions have degree $d$ and tail $\mu$, hence weight $\lambda$. Thus
\[
      M_{\Omega_n}(\lambda)>
          \frac{S^{2r^2}}{S+1}>
          (S+1)^{(r+1)(r+2)}
          \ge M_Z(\lambda).
\]
For the strict numerical inequality use $S+1\le S^{5/4}$ and $r\ge16$. This proves the theorem.

\section{Multiplicity comparison at determinant size of order \texorpdfstring{$m^8\log^2 m$}{m to the eighth power times log squared m}}\label{sec:repsharper}

We sharpen the \hyperref[sec:repmultiplicity]{elementary multiplicity bound} by constructing many independent functions at small widths. At heights at least two we use the centered quadratic coefficient as a metric. Two symmetric operators and one vector generate a basis by words of logarithmic length. This allows the higher coefficients to be read with small determinant weight cost.

\begin{theorem}\label{thm:repsharper}
There is an absolute constant $C$ with the following property. Let $r\ge16m$, $m\ge1$ and
\[
                      n\ge C r^4\log^2 r .
\]
Let $Z$ be an invariant closed cone of degree-$n$ forms on $n^2$ variables, each equal to $L^{n-m}f$ for some linear form $L$ and degree-$m$ form $f$ using at most $r$ variables. Write $Z'$ for the closure of the restrictions to the first $r+1$ variables. Assume for every $j\ge n$ that
\[
                        \dim \mathbb C[Z']_j\le (j+1)^{4r^2}.
\]
Then $M_Z(\lambda)\le M_{\Omega_n}(\lambda)$ in every degree and partition, with notation as in the \hyperref[sec:repmultiplicity]{elementary proof}. More precisely equality with the ambient multiplicity holds on the determinant side for tail area $S\le n$, and if $S>n$ and $M_Z(\lambda)>0$ then the comparison is strict.
\end{theorem}

This applies to every fixed padded orbit. Indeed the restricted forms in the orbit are obtained from a single form by $r+1$ linear substitutions of linear coordinates, involving $(r+1)^2$ parameters. A coefficient function of degree $j$ has degree $nj$ upon evaluation. Hence for $j\ge n$ the dimension is at most $(nj+1)^{(r+1)^2}\le(j+1)^{4r^2}$. In particular one can take $r=m^2$ for the permanent with $m\ge16$.

We may assume $r$ sufficiently large in the proof, taking a larger $C$ if necessary. For clarity on this reduction, one may replace $r$ by a larger fixed threshold $R$ in the auxiliary constructions only. The original upper bound with $r$ stays in force, using the same first $r+1$ coordinates and padding the partition by zeros. The hypothesis $n\ge C r^4\log^2 r$ with enlarged constant ensures room for this change.

\subsection{The upper bound and the width budget}\label{sec:repsharper-1}

As in \hyperref[sec:repweights]{the occurrence proof}, only weights with tail $\mu$ of height at most $r$ and area $S\le md$ need be treated. Take $S>n$ since smaller tails are handled by the trace argument. Each ambient highest-weight polynomial has a common factor equal to the leading coefficient to power $\max(0,d-S)$. Indeed the total number of factors other than the leading coefficient is at most $S$ in each coefficient monomial. Thus the multiplicity on $Z$ is bounded by the Hilbert function of $Z'$ in degree $\min(d,S)$. If $d<n$, this degree is below the range of the hypothesis, but the Hilbert function is nondecreasing for a nonzero reduced cone. A linear form avoiding all its irreducible components acts injectively. The zero cone is immediate. Hence
\[
                       M_Z(\lambda)\le(S+1)^{4r^2}.                \tag{B1}
\]

Use natural logarithms. Set $K=\lceil100r^2\log r\rceil$. For each height $1\le h\le r$ we construct $K$ highest-weight functions with rectangular tails of that height, algebraically independent on a family of determinants with leading coefficient one. Different heights may use different families. Let $B_h$ be the sum of their widths and $D_h$ the sum of their coefficient degrees. We will have
\[
            \sum_h h B_h=O(r^4\log^2 r),\qquad
            \max_h D_h=O(r^3\log^2 r).                              \tag{B2}
\]

\subsection{A short basis from two operators}\label{sec:repsharper-2}

Fix $2\le h\le r$. Take coordinates $t,y_1,\ldots,y_h$ and write an input form as
\[
             F=a t^n+\ell(y)t^{n-1}+\cdots .
\]
When $a\ne0$ define $g_j$ by
\[
              a^{-1} F(t-\ell(y)/(na),y)
                    =t^n+\sum_{j=2}^n t^{n-j} g_j(y).
\]
These are unchanged by shearing the $y$ basis vectors by the first basis vector, which amounts to replacing $t$ by $t+L(y)$. The form $a^j g_j$ is polynomial in the coefficients of $F$, homogeneous of degree $j$. Scaling $t$ by $z$ scales $g_j$ by $z^{-j}$.

Use symmetric multilinear tensors for the $g_j$. Let $Q$ be the matrix of $g_2$, and on $\det Q\ne0$ put $P=Q^{-1}$. Contract two of the indices of $g_3$ with $P$ and use another $P$ to raise the last index, obtaining a vector $v$. Contract the entries of $g_4,g_6$ in pairs with copies of $P$ until each has two indices left, then raise one index to obtain endomorphisms $A,B$. At $Q=I_h$ these tensors can prescribe any vector and any two symmetric matrices. Indeed each partial trace map is onto since its dual is multiplication by a power of the nonzero quadratic form. In each degree $3,4,6$ choose a fixed list of monomials mapping onto a basis, using $O(h^2)$ monomials altogether.

There are $h$ fixed words in $A,B$ of length at most $\lceil\log_2 h\rceil$ whose values on $v$ are generically a basis. Take a breadth-first binary tree with $h$ vertices, $v$ the root vector, $A,B$ the symmetric adjacency matrices for left and right edges respectively.
 Use the words along the paths from the root, applied in path order, including the empty word. At maximum possible depth each resulting vector has exactly the prescribed endpoint with coefficient one, since a walk reaching that depth can only move downward. This is triangular when ordered by depth. Denote the vectors by $v_i$.

For any multiset $i_1,\ldots,i_j$ in $[h]$, $j\ge7$, take the scalar
\[
                   g_j(v_{i_1},\ldots,v_{i_j}).
\]
The scalar is invariant under changes in the $y$ coordinates by contraction. It uses $u=O(j\log(2h))$ copies of $P$, with exactly $2u$ lower tensor indices supplied by the $g$'s since all contractions are complete. Multiply it by
\[
                      a^{2hu} (\det Q)^u .
\]
This is a denominator clearing multiplier. Indeed replacing $P$ by $\operatorname{adj}Q$ leaves total tensor index weight $2u+2(h-1)u=2hu$ among the $g$'s. The resulting polynomial is homogeneous of coefficient degree $2hu$. It has weight $2u$ on each $y$ direction by the determinant character, and $2hu(n-1)$ on the $t$ direction. Its invariance under the shear and the upper unitriangular group in the $y$ directions makes it highest weight. It remains highest weight in any larger space.

\subsection{Choosing the functions and realizing the tests}\label{sec:repsharper-3}

For $h=2$ choose $K$ distinct monomials of degrees $7$ through $k_h=O(\sqrt K)$ in the $y$ variables. For $h\ge3$ choose $K$ monomials of degrees $7$ through
\[
                    k_h=O(1+K^{1/3}/h).
\]
Indeed one can use all triples of distinct indices, giving each index a positive exponent between $3$ and $2+\lceil(K/\binom h3)^{1/3}\rceil$. For each chosen monomial use the function in the \hyperref[sec:repsharper-2]{short-basis construction} with that multiset of indices.

Set $a=1$, $\ell=0$, $Q=I_h$ and use the sparse choices in the \hyperref[sec:repsharper-2]{short-basis construction} giving the tree basis. In degree $j\ge7$ the chosen evaluations are independent linear forms in the coefficients of $g_j$ since the $v_i$ are a basis. Restriction to a suitable set of standard monomial coordinates keeps them independent by choosing pivot columns. Set the remaining coefficients to zero. Across these degrees we have used only $K$ monomials, regardless of how dense the basis change is.

This family is contained in $\Omega_n$. Indeed every expression $t^n+\sum t^{n-j}c_M M(y)$, with $M$ of degree $j\ge2$, is a size-$n$ determinant when $1+\sum_M(j-1)\le n$. Use the cycles with one common central vertex from \hyperref[sec:repweights]{the occurrence proof}. Here $O(h^2+K k_h)=O(r^3(\log r)^{3/2})$ vertices suffice. The $K$ functions are thus independent on a determinant family, and
\[
                   B_h=O(K k_h\log(2h)),\qquad D_h=hB_h .
\]

For $h=1$ take the degree-two functions with even widths $2,4,\ldots,2K$ in the \hyperref[sec:repmultiplicity-2]{elementary rectangular-function construction}. That argument works with these widths directly. The family uses $O(K^2)$ vertices, within the bound on $n$ for large enough $C$. Thus $B_1=O(K^2)$ and $D_1=2K$.

For $h\ge3$ the quantity $hB_h$ is $O(K(r+K^{1/3})\log r)=O(r^3\log^2 r)$, and the height-two contribution is $O(K^{3/2})$. This proves both bounds in (B2).

\subsection{Finishing the comparison}\label{sec:repsharper-4}

Take $S_0=C_0 r^4\log^2 r$ with a fixed $C_0$ large enough that
\[
                 \sum hB_h\le S_0/2,\qquad
                 m\max D_h\le S_0/4 .
\]
Take $C\ge C_0$ in the theorem. Fix $C_0$ before choosing the sufficiently large lower cutoff for $r$. For the finite smaller values, enlarge only $C$ as described above. Let $L=\lfloor S/S_0\rfloor\ge1$. Since the column counts $c_h$ of $\mu$ satisfy $\sum h c_h=S$, there exists $h$ with $c_h\ge 2L B_h$. Take the monomials in that height's $K$ functions with all exponents between zero and $L$. Widths are at most $L B_h\le c_h/2$ and degrees at most $L D_h\le d/4$. Some common width has at least
\[
                  \frac{(L+1)^K}{S+1}>(S+1)^{4r^2}
\]
monomials. Indeed $\log(S+1)\le 5\log r+\log(L+1)$ for sufficiently large $r$, and $\log(L+1)\ge\log2$.

Normalize degrees by the leading coefficient, which equals one on the test family. Remove the common rectangular tail from $\mu$. The remaining partition has area at least $S/2$, so the \hyperref[sec:repweights]{block construction} realizes it in degree at most $3S/r\le3d/16$. Apply this common multiplier, then pad to degree $d$ with the leading coefficient. Independence persists by irreducibility. This strictly exceeds (B1), proving the theorem.

In terms of large permanent size $m$ this gives full multiplicity domination once $n\ge C' m^8\log^2 m$. The threshold for occurrence alone in the companion proof is smaller.

\section{Polynomially many powers suffice for all representation multiplicities of one orbit}\label{sec:repunpadded}

Work over $\mathbb C$. Let $W=\mathbb C^N$, $p\in\operatorname{Sym}^m W^*$ a form using at most $m^2$ linear coordinates, and let $Z_p$ be its affine orbit closure under $\mathrm{GL}(W)$. Write $\Sigma_s$ for the closure of sums of $s$ powers $L^m$ of linear forms. For any of these varieties let $M_Y(\lambda)$ denote the multiplicity of the irreducible module of polynomial weight $\lambda\vdash md$ in the degree-$d$ coordinate ring.

\begin{theorem}\label{thm:repunpadded}
There is an absolute integer $C$ such that for every $m\ge2$, $N\ge m^2$, every individual $p$ as above, every coefficient degree $d$ and every $\lambda\vdash md$,
\[
                       M_{Z_p}(\lambda)\le M_{\Sigma_{m^C}}(\lambda).
\]
\end{theorem}

In particular, take $s=m^C$ and $N=s^2$. The orbit closure of $\operatorname{tr}(X^m)$, for a matrix of variables of size $s$, contains $\Sigma_s$ by diagonal substitutions. Thus the full orbit-closure multiplicity test cannot prove a superpolynomial lower bound against \textbf{unpadded matrix powering} for the permanent, or even against sums of powers for any single such form. For example, the squarefree monomial in $m$ variables has border Waring rank at least $\binom m{\lfloor m/2\rfloor}$ by the dimension of its derivatives of order $\lfloor m/2\rfloor$. The multiplicity comparison remains true despite that exponential lower bound.

\href{https://arxiv.org/abs/1611.00827}{Gesmundo, Ikenmeyer and Panova} introduced this homogeneous matrix powering comparison and obtained an impossibility result for orbit occurrence obstructions. Our statement is about all multiplicities on the closures. The use of a single orbit is essential for our upper bound. In particular the proof does not compare against the union of all orbits on $m^2$ variables. The conclusion does not compare copies inside a fixed isotypic space.

\subsection{Strategy and reduction to bounded height}\label{sec:repunpadded-1}

Use $r=m^2$. The coordinate ring of $Z_p$ has only highest weights with at most $r$ rows. Indeed a highest-weight function is a linear combination of column alternations on polarized slots in the basis directions, and a column longer than $r$ vanishes under every substitution into $p$. Also any highest-weight function of length at most $r$ uses only coefficients in the first $r$ variables by its diagonal weight. Thus we may work throughout with $r$ variables and evaluations on $p$ under arbitrary substitutions in those variables. A highest-weight polynomial in the first $r$ variables is also highest weight in every larger ambient space. Here we use the upper unitriangular group on the basis directions, so $e_j$ may change by earlier $e_i$. Complete reducibility identifies multiplicity on a closed invariant variety with the dimension obtained by evaluating ambient highest-weight polynomials there.

It suffices to treat all sufficiently large $m$. For any finite remaining range take $C$ large enough that every form in $m^2$ variables is a sum of at most $m^C$ powers, possible by spanning. In the proof, a polynomial bound means bounded by a fixed polynomial in $m$, uniform in every auxiliary height, partition, form and degree in question.

Put
\[
              S=\sum_{i=6}^r\lambda_i.
\]
We call the first five variables low. The argument uses the following two observations.

\begin{itemize}
\item If $S$ is at most a sufficiently large fixed power of $m$, the entire ambient highest-weight space survives on a suitable secant. In fact each coefficient monomial uses at most $S$ coefficients involving any later variable. Fix a low form $f_0$ and evaluate at $f_0+\sum_{i=1}^S a_i L_i^m$. If a highest-weight function vanishes in all these tests, take mixed derivatives in any $j\le S$ distinct $a_i$ at zero. As powers span, its derivatives through order $S$ at $f_0$ vanish in all directions. This includes order zero. Taylor expansion in the non-low coefficients for arbitrary $f_0$ proves the function is zero. Every low form itself uses at most $\binom{m+4}4$ powers.
\item For larger $S$, some height $6\le h\le r$ occurs in at least $S/r^2$ columns. We will show that one can use this height for many independent highest-weight functions and absorb all remaining columns except a low factor at polynomial cost. The fact that the first five row lengths need not be bounded in terms of $S$ requires a separate upper bound.
\end{itemize}

\subsection{Removing low factors in the upper bound}\label{sec:repunpadded-2}

We use the following standard consequence of invariant theory. Under the upper unitriangular subgroup of $\mathrm{GL}_5$ acting on the first five directions, the invariant ring of coefficient polynomials in the $r$-variable forms is generated in degrees at most $B$, polynomially bounded in $m$.

Here are details. As a module for $\mathrm{SL}_5$ the space of forms is a direct sum of copies of $\operatorname{Sym}^j(\mathbb C^5)^*$ for $0\le j\le m$. Adjoin one copy of each $\bigwedge^i\mathbb C^5$ for $1\le i\le4$. Invariants under $\mathrm{SL}_5$ on this enlarged space surject onto the required unitriangular invariants by specializing the extra vectors to $e_1\wedge\cdots\wedge e_i$. Indeed the latter are fixed by the upper unitriangular group. Conversely, for each highest-weight vector in a coefficient space, the irreducible module it generates occurs as the Cartan component of the tensor product of the corresponding fundamental exterior powers, with the tensor of the standard wedges as highest-weight vector. Equivariantly projecting this product onto the module and evaluating in the coefficient space gives the lifting. Repeated identical factors can be assigned the same extra variable. The fifth wedge is trivial for $\mathrm{SL}_5$.

For each repeated module it suffices to retain as many copies as its dimension. Indeed polarize by the general linear group on its multiplicity space. The highest-weight vectors of that group use only this many copies, by the Cauchy decomposition of polynomials on matrices, and their translates span. These changes of copies commute with $\mathrm{SL}_5$ and the argument applies simultaneously to all repeated modules. Thus generators for this smaller space and their translates suffice on the larger one. The smaller representation has polynomial dimension and weights of norm $O(m)$. Apply Derksen's degree bounds for invariant rings of a fixed reductive group, see \href{https://www.ias.edu/sites/default/files/video/Derksen.pdf}{Derksen, \emph{An Introduction to Invariant Theory}, slides on polynomial degree bounds}. This proves the claim. Take generators homogeneous and of diagonal weight by decomposing into such components.

Lift a highest-weight vector of weight $\lambda$ to ambient polynomials. Express it as a sum of products of these generators with total weight $\lambda$ and degree $d$. Every individual generator has weakly decreasing nonnegative weights in the first five coordinates, by unitriangular invariance there. There are at most $S$ factors involving variables outside the first five, counting occurrences. Set those aside. The remaining factors are low highest-weight polynomials. Set aside also enough of these to ensure that the fifth component of the total weight set aside is at least $\lambda_6$. This needs at most $\lambda_6\le S$ additional factors, since $\lambda_5\ge\lambda_6$, and whenever the component is too small some remaining low factor has positive fifth component.

The weight of the low factors retained is a partition $\beta$ of at most five rows, with $|\beta|$ divisible by $m$. The residual weight $\eta=\lambda-\beta$ is a partition by the choice of fifth component and satisfies $|\eta|\le 2mBS$. Its columns of heights greater than five have exactly their original counts. Put $D_\beta$ equal to the ambient dimension of the low highest-weight space of weight $\beta$.

There are at most $(2mBS+1)^5$ possible $\beta$, by counting the first five residual entries. For each, the residual products on the orbit of $p$ are polynomials in at most $r^2$ substitution parameters, of degree at most $2mBS$. Thus when the multiplicity is positive, for some one of these $\beta$ we have
\[
               M_{Z_p}(\lambda)\le D_\beta(2mBS+1)^{r^2+5}.       \tag{D1}
\]
This upper bound counts products by spanning. We never require the individual residual products to be highest weight for the full group.

\subsection{A family of polynomials of polynomial Waring rank}\label{sec:repunpadded-3}

Fix $6\le h\le r$. Let $U$ be the first $h$ basis directions and put $a=\sum_{i=1}^h x_i^m\in\operatorname{Sym}^m U^*$. We recall that there is an $\mathrm{SL}(U)$-invariant polynomial $I$ of degree $2h$ with $I(a)=1$. In odd degree use \href{https://arxiv.org/abs/1511.02927}{Bürgisser and Ikenmeyer, Proposition 3.24}, since $2h\le2m^2\le\binom{2m}{m}$ for large $m$. In even degree alternate the $h$ positions of $h$ forms in each of the $m$ slots and take the square. At the Fermat form the terms have equal positive sign. In both cases
\[
                I(f\circ g)=\det(g)^{2m} I(f),\qquad g\in\mathrm{GL}(U).
\]

Work with a linear space $\mathcal L$ of $r$-variable forms $F$ spanned by the following monomials.

\begin{itemize}
\item All degree-$m$ monomials in the first six variables.
\item $x_i^m$ for all $i$ and $x_i^u x_j^{m-u}$ for distinct $1\le i,j\le h$, $u=2,3$.
\item $x_j M_j$ for $h<j\le r$, where $M_j$ are distinct non-pure degree-$(m-1)$ monomials in the first six variables. There are enough for large $m$.
\end{itemize}

This uses polynomially many monomials, each supported on at most seven variables, hence every member has polynomially bounded Waring rank by spanning in at most seven variables. We identify a form with its symmetric multilinear polarization, and write $f=F|_U$. For general $F$ in this space,
\[
              \mathbb C^r\longrightarrow\operatorname{Sym}^{m-1}U^*,
               \qquad v\longmapsto F(v,-,\ldots,-)|_U
                                                                    \tag{D2}
\]
is injective. At the sum of the pure powers and the terms of item 3 this follows from monomial independence. We shall use only $F$ in nonempty open sets of this irreducible family.

\subsection{Endomorphisms from the first \texorpdfstring{$h$}{h} directions}\label{sec:repunpadded-4}

We exhibit a list of rational endomorphisms of $U$ depending on $f$, transforming by conjugation under $\mathrm{GL}(U)$, spanning all endomorphisms for general $F\in\mathcal L$. They are scale invariant, with denominators powers of $I$ of polynomially bounded exponent and polynomially bounded numerator degrees. Contractions pair upper (vector) indices with lower (covector) indices. Under $f\mapsto f\circ g$ lower slots transform by precomposition with $g$ and upper slots by $g^{-1}$.

Start with the upper tensor
\[
                P(f)=\frac{dI_f}{2I(f)}\in\operatorname{Sym}^m U .
\]
It has the indicated transformation property by invariance up to character. At $a$ it equals $\sum e_i^{\otimes m}$ by the diagonal $m$th roots of unity, permutation symmetry and Euler's identity. Construct a lower tensor $f_0$ by taking $m$ copies of $f$ with one free slot each, and $m-1$ copies of $P$, contracting one pair for each edge of the complete bipartite graph between the two sets of copies. It scales as $f$ does and $f_0(a)=a$ by connectedness.

For a perturbation $f=a+\epsilon H$ with $H$ supported on the mixed monomials of item 2,
\[
                           f-f_0=\epsilon H+O(\epsilon^2).
\]
Indeed after removing one vertex from the contraction graph the rest is still connected, so at first order all the indices outside the differentiated vertex are equal in a nonzero summand. For a differentiated lower vertex $H$ has no component with $m-1$ equal indices. For an upper vertex the derivative of $P$ has no component with $m$ equal indices, since each such component is invariant under the diagonal $m$th roots of unity and none of the perturbations has trivial character.

Here are details of a wiring fact used to compute leading terms. At $a$, connected contractions of copies of $P$ and $f$ equate all their free indices and sum over their common value. Given $A$ upper and $B'$ lower free ports with $A-B'$ a nonnegative multiple of $m$, $A\le m^2+1$ and $B'\le1$, we can arrange such a connected contraction. Take $m+2$ lower vertices and $(m+2)+(A-B')/m$ upper vertices, each of valence $m$. Use an alternating path through all lower vertices and as many upper vertices, attaching the remaining upper vertices as leaves to lower ones, distributed to respect the valence bound.

There are still at least $B'$ lower ports unused, hence at least $A$ upper ones by subtraction. Reserve the designated free ports and pair the remaining ones arbitrarily across the two sides, allowing parallel edges. This constructs a rational tensor with the required leading term.

Take $m$ copies of $f-f_0$ and define two endomorphisms $D,E$ as follows. To give an index a common value, use the connected construction just described with one upper port per lower index to be tied together, also including the indicated external ports. In each endomorphism the two common values $i,j$ use separate constructions.

\begin{itemize}
\item For $D$, give the first two indices of each copy value $i$, and the other indices value $j$. Include an external upper and lower port at $i$. The leading term at order $\epsilon^m$ is diagonal with entries $\sum_j H_{i^2 j^{m-2}}^m$, using repeated indices as subscripts.
\item For $E$, do the same except that in one copy the first three indices have value $i$. Include an external \textbf{lower} port at $i$ and an external \textbf{upper} port at $j$. For $i$ the port counts are $(2m+1,1)$ and for $j$ they are $(m(m-2),0)$. The leading entry in row $j$ and column $i$ is
\end{itemize}
\[
                  H_{i^2 j^{m-2}}^{m-1} H_{i^3 j^{m-3}} .
\]

These formulas concern the leading terms only. The full endomorphisms use the indicated contractions with $P(f)$ and $f$, so they transform by conjugation and are scale invariant. The mixed components used for distinct ordered pairs and exponents are independent coordinates when $m>6$. For a general $H$ the first leading matrix has distinct diagonal entries and the second has every off-diagonal entry nonzero. They generate the full matrix algebra by diagonal interpolation and multiplication with diagonal matrix units on either side.

Thus words of length at most $2h$ in $D,E$, including the identity, span all endomorphisms generically. Indeed for the leading pair this follows from products of diagonal projectors of degree at most $h-1$ on either side of the second matrix, and for the full pair by taking a nonzero minor after scaling both matrices by $\epsilon^{-m}$. Fix $h^2$ such words $B_1,\ldots,B_{h^2}$ giving a generic basis. Each word has polynomially many occurrences of $f,P$ on expanding a contraction term. More explicitly $f_0$ uses fewer than $2m$ vertices, each of $D,E$ at most $2m^2+10m+10$, and the words multiply this by at most $2h$. Hence after inserting $P$ their denominator exponents and numerator degrees have the asserted polynomial bounds.

\subsection{Independent rectangular functions over the low coefficients}\label{sec:repunpadded-5}

Take the rational invariants
\[
     \operatorname{tr}(B_i B_j),\qquad
     \operatorname{tr}(B_i B_j B_k),\qquad
     f\big((B_{i_1}\otimes\cdots\otimes B_{i_m})P\big)
\]
for every choice of indices. The last pairing uses the multilinear tensor of $f$. These are homogeneous of degree zero in $f$. The list may be large, but the degree bounds for each entry are polynomial.

They determine the restriction $f$ of a general member of $\mathcal L$ up to $\mathrm{GL}(U)$ and a scalar. Indeed the first two lists reconstruct the multiplication table in the basis $B_i$ by nondegeneracy of the trace pairing. Two such bases with the same data are conjugate by the inner automorphism theorem for matrix algebras. After alignment the last list determines $f\otimes P$ by nondegeneracy of the pairing with $\operatorname{End}(U)^{\otimes m}$. Both factors are nonzero. This proves the assertion.

On the linear space of possible restrictions $f$, general fibers on this open set have dimension at most $h^2+1$. Hence the transcendence degree of these invariants there is at least
\[
                       \binom{m+5}{5}-h^2-1,
\]
by the dimension of all forms in the first six variables. Adjoin $I$ to the list and multiply each rational invariant by a positive power of $I$ sufficient to clear denominators. This preserves the generated field when $I$ is included. The resulting polynomials in $F$ are highest-weight functions of rectangular shape of height $h$ and width a positive multiple of $2m$, since they depend only on the restriction and transform by the corresponding determinant character. Their widths are polynomially bounded. Even over the field generated by the coefficients in the first five variables the transcendence degree is at least
\[
                   \binom{m+5}{5}-h^2-1-\binom{m+4}{4}>16r^2
\]
for all sufficiently large $m$. Select $K=16r^2$ of the polynomials algebraically independent over that field on $\mathcal L$. Denote them by $Q_1,\ldots,Q_K$.

\subsection{All small residues can be absorbed in one height}\label{sec:repunpadded-6}

Let $\gamma$ be any partition with at most $r$ rows, size divisible by $m$, and fewer than $2m$ columns at each height. We show that for some nonnegative multiple $L$ of $2m$, polynomially bounded in $m$, there is a highest-weight polynomial of weight
\[
                           \gamma+(L^h)
\]
nonzero on $\mathcal L$. Empty $\gamma$ is allowed.

Form the tensor of the columns of $\gamma$ by taking for each height $j$ the alternating tensor on $e_1,\ldots,e_j$. Apply the linear map (D2) to each slot, retaining the resulting $m-1$ lower indices in $U$ per slot. By injectivity this tensor is nonzero generically. Pair it with $P^{\otimes (m-1)|\gamma|/m}$, allowing an independent basis endomorphism $B_i$ on each upper slot before pairing. Some choice gives a nonzero rational function. Indeed at a point where the bases span and (D2) is injective, tensor products of all endomorphisms span all endomorphisms of the tensor power, so their images of a nonzero tensor span the tensor power.

Under an upper triangular substitution on all $r$ directions, $U$ is stable. The action on the internal indices cancels by covariance of the rational tensors, and the external alternating tensors contribute exactly the weight $\gamma$. Thus multiplying the rational function by a power of $I$ to clear denominators gives the requested polynomial. Its added width is $2m$ times the exponent used. This exponent is polynomially bounded by the bounds of the \hyperref[sec:repunpadded-4]{endomorphism construction} and $|\gamma|\le 2m r^2$. This step uses the many columns at height $h$ to handle columns of \textbf{every} other height, including those taller than $h$.

\subsection{Comparing in one weight}\label{sec:repunpadded-7}

Choose a constant $A$ sufficiently large that all the following hold for $S>m^A$ and $m$ sufficiently large.

\begin{itemize}
\item $2mBS+1\le S^2$.
\item With $J$ bounding the widths from the \hyperref[sec:repunpadded-5]{rectangular-function construction} and $L_0$ bounding $L$ in the \hyperref[sec:repunpadded-6]{residue construction}, we have
\end{itemize}
\[
                    2m+L_0+KJ S^{1/4}\le S/r^2.
\]

This is possible by the polynomial bounds independent of $S,d,\lambda$. Take $\beta,\eta$ from (D1). Choose $h\ge6$ with at least $S/r^2$ columns in $\eta$, as in the \hyperref[sec:repunpadded-1]{initial reduction}. Reduce all column counts of $\eta$ modulo $2m$ to obtain $\gamma$. Its size remains divisible by $m$. Use the \hyperref[sec:repunpadded-6]{residue construction} to obtain one nonzero polynomial for $\gamma+(L^h)$.

Consider all monomials in $Q_1,\ldots,Q_K$ with individual exponents between zero and $\lfloor S^{1/4}\rfloor$. Their widths are multiples of $2m$ at most $KJ S^{1/4}$. More than $S^{4r^2}$ monomials are available, so some common width $b$ has more than $S^{4r^2}/(S+1)$ monomials.

Subtract from $\eta$ the columns of $\gamma$ and $L+b$ further columns of height $h$. The remaining counts are nonnegative multiples of $2m$. At each height $i$ use a suitable power of the determinant-character invariant of width $2m$ on the first $i$ directions, as in the \hyperref[sec:repunpadded-3]{test-family construction}. This applies also to $i=1$ by using the square of the leading coefficient. They are all nonzero on $\mathcal L$ since it includes the Fermat form. Multiplying those common factors and the common residue factor by each selected monomial gives functions of weight $\eta$. Multiply further by a basis of the $D_\beta$ low functions. All resulting functions have weight $\lambda$, hence degree $d$. They remain linearly independent on $\mathcal L$ because the common factors are nonzero there, the selected monomials are independent over the low coefficient field, and the low forms are arbitrary on the family.

For polynomially large $s$ the family is contained in $\Sigma_s$. We have proved
\[
          M_{\Sigma_s}(\lambda)
            > D_\beta\,\frac{S^{4r^2}}{S+1}
            > D_\beta\, S^{2r^2+10}
            \ge M_{Z_p}(\lambda)
\]
whenever $S>m^A$ and $M_{Z_p}(\lambda)>0$. For $S\le m^A$ use the \hyperref[sec:repunpadded-1]{initial reduction} with $s\ge m^A+\binom{m+4}{4}$. A single absolute exponent in the theorem suffices. The argument uses neither a degree cap on $\lambda$ nor any multiplicity formula for the dense orbit in place of the closure.

\section{Why the family theorems require a Hilbert-function hypothesis}\label{sec:familyguide}
The single-orbit comparisons are uniform in the chosen form, but that does not automatically imply a comparison for a union of orbits. If $X_1$ and $X_2$ are invariant cones, then a polynomial function on $X_1\cup X_2$ is constrained by its values on both components; the dimension of its degree-$j$ coordinate-ring piece can exceed either separate dimension. A construction that provides enough determinant or secant functions for each single orbit may therefore be too small for their union. The family theorems replace a count of individual forms by an explicit bound on the Hilbert function of the invariant closure.

\subsection{From component degree to coefficient growth}
Let $Y$ be a projective irreducible component of dimension $u$ and degree $e$. Its degree-$j$ homogeneous coordinate functions have dimension at most $e\binom{j+u}{u}$. This estimate is worth deriving because it explains the hypotheses in Section~\ref{sec:repfamilies}. Intersect $Y$ with a general hyperplane $H$. Multiplication by the linear equation of $H$ gives an exact sequence on the homogeneous coordinate ring up to the usual quotient by the hyperplane equation. Thus the increase of the Hilbert function from $j-1$ to $j$ is at most the degree-$(j)$ Hilbert function of $Y\cap H$. The section has dimension $u-1$ and degree $e$ when it is proper and reduced. Induction on $u$, starting with at most $e$ points for $u=0$, gives
\[
 H_Y(j)-H_Y(j-1)\le e\binom{j+u-1}{u-1}.
\]
Summing with the hockey-stick identity yields $H_Y(j)\le e\binom{j+u}{u}$. The case of a zero-dimensional cone is treated directly; see also Chardin\cite{Chardin} for Hilbert-function bounds in terms of component dimensions and degrees. A closed union injects into the direct sum of the coordinate rings of its irreducible components, so its Hilbert function is bounded by the sum of these component bounds. If dimensions are at most $m^b$ and total component degree is at most $\exp(m^b)$, then
\begin{equation}\label{eq:family-hilbert}
 H_{X_r}(j)\le \exp(m^b)(1+j)^{m^b},
\end{equation}
using $\binom{j+u}{u}\le(1+j)^u$. This is a sufficient condition; the proof of multiplicity domination needs only \eqref{eq:family-hilbert}, not a chosen decomposition into components.

The distinction between projective dimension and the number of coefficient variables matters here. A form may have $r=m^a$ essential variables and still belong to a family with much smaller parameter dimension. Conversely, the fact that each individual orbit has a uniform dimension bound does not control the total degree or number of components of a union. Formula~\eqref{eq:family-hilbert} supplies the missing uniform information in every coefficient degree $j$.

\subsection{How the upper bound changes for a family}
The unpadded proof first separates the low part $\beta$ of a partition from its transverse part $\eta$. For the family version choose
\[
 q=\max(2a+1,b+1,5)
\]
low variables, with $r=m^a$. The inequalities $q>2a$ and $q>b$ are not cosmetic. The first leaves a polynomial reserve of monomials in the first $q+1$ directions after the $r^2$ substitution coordinates have been accounted for. The second makes that reserve large enough to supply more than $32m^b$ independent rectangular functions. Because $q$ is fixed once $a,b$ are fixed, invariant-generator bounds for $\mathrm{SL}_q$ remain polynomial in $m$.

As in the single-orbit argument, set $S=\sum_{i>q}\lambda_i$. After low factors and factors containing later variables are set aside, the residual coefficient degree is bounded by a polynomial in $S$ with generator bound $B=m^{O_{a,b}(1)}$. The dimension of possible evaluations is now controlled by $H_{X_r}(j)$, not by a parameterization of one orbit. The number of low-weight possibilities is bounded by $(2mBS+1)^q$, and the residual degree is at most $2BS$. Consequently the upper multiplicity has the form
\begin{equation}\label{eq:family-upper}
 M_X(\lambda)\le D_\beta(2mBS+1)^q\exp(m^b)(1+2BS)^{m^b}.
\end{equation}
This formula shows exactly where the family hypothesis enters: it replaces one factor in the single-orbit upper bound. No extra family assumption is used in the determinant or secant lower construction.

For $S>m^A$ with $A=A(a,b)$ sufficiently large, one height beyond the first $q$ rows has at least $S/r^2$ columns. The test family uses all degree-$m$ monomials in the first $q+1$ variables and selected $M_j$ on the same variables. Since $q>a$, there are enough distinct low monomials for the $r$ later directions. Since $q$ is fixed, this test family has polynomial Waring order. The rectangular-function construction supplies at least $K=32m^b$ algebraically independent functions over the low coefficient field. Their repeated products grow faster than the right side of \eqref{eq:family-upper}, after the width and residue budgets are paid. For $S\le m^A$, the low-direction derivative construction gives the full ambient multiplicity with a larger but still polynomial Waring order. Increasing a constant handles finitely many small $m$. These three regimes are necessary for uniformity in both $m$ and the unbounded coefficient degree.

\subsection{A class of parameterized families}
The Hilbert-function hypothesis has a concrete use beyond a single algebraic family. Suppose there are at most $\exp(m^c)$ polynomial templates, each with at most $m^c$ scalar parameters and degree at most $\exp(m^c)$ in those parameters. Include arbitrary linear substitutions from $r=m^a$ essential variables. Such substitutions add $r^2$ matrix parameters. A degree-$j$ coefficient function pulled back along one template becomes a polynomial of degree at most $j(m+\exp(m^c))$ in at most $r^2+m^c$ parameters. Counting monomials in those parameters and summing over templates bounds the Hilbert function by the shape of \eqref{eq:family-hilbert} for some fixed exponent $b$. The closed condition that the span of first derivatives has dimension at most $r$ ensures the essential-variable bound survives Zariski closure in characteristic zero.

Division-free arithmetic circuits with bounded size and bounded Boolean summation bits provide one such collection of templates. With scalar constants treated as parameters, there are exponentially many discrete circuit descriptions in a polynomial of $m$, but each description has polynomially many scalar parameters. At each multiplication gate, parameter degree at most doubles; addition and summation do not increase the maximum degree. Thus every coefficient map has degree at most exponential in a polynomial of $m$, fitting the previous estimate. The resulting secant-order bound depends on the chosen resource polynomials. It does not produce an evaluation circuit for those forms, and it is not uniform over arbitrarily growing resource bounds.

\subsection{The padded family criterion}
The fifth-power determinant comparison has a separate, more economical family hypothesis. If $Z'$ denotes the closure of restrictions of the padded cone to its first $r+1$ variables, it suffices that
\[
 \dim\C[Z']_j\le(j+1)^{4r^2}\qquad(j\ge n).
\]
For small transverse mass $U$, the rooted-tree determinant representation works simultaneously for every member because its construction uses retained coefficient positions rather than a particular form. For large $U$, the displayed Hilbert bound controls the upper multiplicity by $(S+1)^{4r^2}$. In the range $S+1\le(U+1)^2$, the packet construction already exceeds that target. In the complementary range $S+1>(U+1)^2$, some height at most five contains many columns; products of short-basis functions, pigeonholed to a common width, provide the lower bound. This second branch is why the family proof has an additional short-height argument even though its single-orbit counterpart already has a more specialized upper estimate.

\section{Multiplicity domination for families of low dimension and bounded degree}\label{sec:repfamilies}

Over $\mathbb C$, for a closed invariant cone $X$ of forms of degree $m$ in $N$ variables write $M_X(\lambda)$ for its coordinate ring multiplicity at a partition of $md$. Write $\Sigma_s$ for the cone of forms of border Waring rank at most $s$.

\begin{theorem}\label{thm:repfamilies}
Fix a pair of integers $a,b\ge1$. There is a constant $C=C(a,b)$ with the following property for all $m\ge2$. Let $r=m^a$. Assume the forms of $X$ each use at most $r$ linear coordinates, which may vary with the form. Write $X_r$ for the closure of restrictions to the first $r$ variables, extending by unused variables if necessary. Suppose
\[
             H_{X_r}(j):=\dim\mathbb C[X_r]_j
                   \le \exp(m^b)(1+j)^{m^b}
                       \qquad (j\ge0).
\]
Then
\[
                     M_X(\lambda)\le M_{\Sigma_{m^C}}(\lambda)
\]
for all coefficient degrees $d$ and partitions $\lambda\vdash md$.
\end{theorem}

For instance it suffices that $\dim X_r\le m^b$ and the sum of degrees of the irreducible components be at most $\exp(m^b)$. The key issue is simultaneous domination in \textbf{every} coefficient degree.

\subsection{Hilbert function criterion}\label{sec:repfamilies-1}

For the stated geometric sufficient condition, restriction to the irreducible components is injective on functions. On a projective irreducible component of dimension $u$ and degree $e$, the dimension of sections of $\mathcal O(j)$ is at most $e\binom{j+u}{u}$. One proof is induction using a general hyperplane, whose section is reduced by Bertini and has total degree $e$. Multiplication by its equation shows the difference between consecutive dimensions is at most the dimension on the section. Start with dimension one for $j=0$, and for $u=0$ the bound is immediate. Passing to homogeneous coordinate rings can only lower these dimensions. Use $\binom{j+u}u\le(1+j)^u$ and treat the zero cone directly. See also \href{https://webusers.imj-prg.fr/~marc.chardin/publications/textes/01.Hilbert.pdf}{Chardin on Hilbert function bounds}.

\subsection{Proof of domination}\label{sec:repfamilies-2}

We give the changes to \hyperref[sec:repunpadded]{the proof for a single orbit}, retaining its section numbering. Fix
\[
                  q=\max(2a+1,b+1,5)
\]
as the number of low variables. Assume $m$ sufficiently large depending on $a,b$. The remaining finite range is immediate by spanning degree-$m$ forms in $r$ variables by powers. In proving the lower bounds on the secant we may work in $r$ variables, since highest-weight functions of length at most $N$ only use coefficients supported in the first $N$. Restriction of a sum of powers is again a sum of powers. All weights on $X$ have length at most $r$, by column alternation. The case $N\le q$ also follows directly by spanning.

In the \hyperref[sec:repunpadded-1]{initial reduction} take $S=\sum_{i>q}\lambda_i$. The Taylor argument applies unchanged, since all low forms require at most $\binom{m+q-1}{q-1}$ powers. In the \hyperref[sec:repunpadded-2]{low-factor argument} use $\mathrm{SL}_q$ and the first $q-1$ exterior powers. The same generator bound $B=m^{O_{a,b}(1)}$ holds since $q$ is fixed. Set aside products containing later variables and, as needed, extra low factors until the residual component at $q$ is at least $\lambda_{q+1}$. Again at most $2S$ factors are set aside, so the number of possible low weights $\beta$ is at most $(2mBS+1)^q$. The degree of the residual product is fixed once $\beta$ is fixed and at most $2BS$. Its evaluations on $X$ are determined by $X_r$. Thus for some low weight $\beta$ we have
\[
             M_X(\lambda)\le D_\beta(2mBS+1)^q
                               \exp(m^b)(1+2BS)^{m^b},
\]
where $D_\beta$ is the dimension of the low highest-weight space. We only consider $\lambda$ with $M_X(\lambda)>0$.

For $S>m^A$, with $A$ a sufficiently large constant depending on $a,b$, choose the height $h\ge q+1$ of at least $S/r^2$ columns. In the \hyperref[sec:repunpadded-3]{test-family construction} and \hyperref[sec:repunpadded-4]{endomorphism construction} use all monomials in the first $q+1$ variables in the test family, and take the $M_j$ on those same variables. Their number suffices because $q>a$. The family remains of polynomial Waring rank since the supports have at most $q+2$ variables. The Fermat invariant condition $2h\le\binom{2m}{m}$ holds uniformly for $h\le m^a$ for large $m$. All contraction costs stay polynomial.

By the \hyperref[sec:repunpadded-5]{rectangular-function construction} we have at least
\[
                     \binom{m+q}q-r^2-1-\binom{m+q-1}{q-1}
\]
algebraically independent rectangular functions over the low coefficient field. This exceeds $K=32m^b$ for large $m$. Use these $K$ functions. The \hyperref[sec:repunpadded-6]{residue construction} applies with $|\gamma|\le2mr^2$ as before. Since all costs are polynomial in $m$, take $A$ large enough for the width inequality of the \hyperref[sec:repunpadded-7]{final comparison} and $2mBS+1\le S^2$. For large $m$ we obtain
\[
 M_{\Sigma_{m^C}}(\lambda)>
          D_\beta S^{8m^b}/(S+1)
          > D_\beta S^{2q+3m^b}
          \ge M_X(\lambda)
\]
for a fixed sufficiently large $C$. This proves the theorem.

\subsection{Application to coefficient families with many discrete choices}\label{sec:repfamilies-3}

Here is a direct way of meeting the hypotheses. Suppose the input forms in $r=m^a$ variables come from at most $\exp(m^c)$ polynomial maps of at most $m^c$ parameters each, of degree at most $\exp(m^c)$, where $c$ is fixed. Take the invariant cone obtained by closing under arbitrary linear substitutions into $N$ variables and taking the Zariski closure. Every member uses at most $r$ linear coordinates, since the span of all first derivatives has dimension at most $r$, a closed rank condition equivalent to that property in characteristic zero. Restricting back to the first $r$ variables requires at most $r^2$ free matrix entries. A degree-$j$ coefficient function on any such component thus pulls back to a polynomial of total degree at most $j(m+\exp(m^c))$ in at most $r^2+m^c$ variables. Counting individual exponents and summing over the maps gives the stated Hilbert bound for some fixed $b$.

In particular fix polynomial bounds on the number of variables, the size of a division-free binary arithmetic circuit with scalar constants and the number of Boolean summation bits. Consider the degree-$m$ homogeneous outputs obtained by summing the circuit over these bits. One can also take just the homogeneous degree-$m$ component of such an output. There are at most exponentially many circuit descriptions in a polynomial in $m$ when scalar values are left as parameters. Each has polynomially many scalar parameters. Coefficients have at most exponential degree in a polynomial in $m$ as functions of those parameters, since every product at most doubles the running maximum degree and summation introduces no additional degree. Thus the conclusion holds for the entire invariant closed family at \textbf{each fixed choice of polynomial resource bounds}, with a polynomial number of powers depending on the chosen bounds.

This includes families described by the Valiant exponential-sum model. It does not give circuits for evaluating them. In particular the power bound may depend on the circuit and witness length bounds but is uniform over the circuit architectures and scalars within them.

\section{Quantitative anatomy of the unpadded comparison}\label{sec:quantguide}
This section isolates the bookkeeping behind the two unpadded bounds proved in Sections~\ref{sec:repunpaddedquant} and~\ref{sec:repshared}. Three scales must be kept separate: $m$ is the degree of the input form, $r=m^2$ is the number of essential variables, and $S=\sum_{i\ge6}\lambda_i$ is the partition mass outside the first five rows. The Waring secants used as test varieties have order polynomial in $m$; the coefficient degree and $S$ are unbounded. The proof therefore cannot choose a test family whose size depends on $S$. Its adjustable resource is the number of copies of a fixed collection of highest-weight functions.

\subsection{Why the low five rows are separated}
Write $\lambda=\beta+\eta$, where $\beta$ lies in the first five rows and $\eta$ accounts for transverse columns. The notation $D_\beta$ denotes the full ambient multiplicity associated with the low part. The upper bound used in the quantitative argument has the form
\begin{equation}\label{eq:quant-upper}
 M_{Z_p}(\lambda)\le D_\beta(2mBS+1)^{r^2+5},
\end{equation}
where $B$ bounds degrees of generators for a fixed invariant ring. The factor $D_\beta$ cannot be hidden in an asymptotic constant: $\beta$ can be large even when transverse mass is small. The lower construction ultimately multiplies an independent transverse family by a basis of low coefficient functions, recovering this factor.

The invariant-theoretic estimate in the proof gives $B\le m^{60}$ once $m$ is sufficiently large. A polynomial exponent of this scale arises by compressing the relevant $\mathrm{SL}_5$-module to dimension $O(m^9)$: its summands come from pairs of monomials in five variables of degrees at most $m$, together with auxiliary exterior powers. Action matrices have degree at most $4m$ when inverses are expressed by cofactors. Derksen's generator bound~\cite{Derksen} is then polynomial in $m$ with exponent independent of the coefficient degree. The proof uses the coarse $m^{60}$ envelope. Once $S$ exceeds a fixed multiple of $m^8$, the parenthesis in \eqref{eq:quant-upper} is absorbed in $S^{12r^2}$. For the earlier tenth-power argument it is absorbed in $S^{10r^2}$ when $S$ exceeds a larger $m^{10}$ threshold.

This yields a dichotomy. For small $S$, derivatives in finitely many low directions produce the entire ambient multiplicity. For large $S$, a polynomial parameter-count bound suffices because the lower construction grows faster than any fixed power of $S$ allowed by \eqref{eq:quant-upper}. No bound on the first row is assumed: a large first row can be compensated by powers of the leading coefficient without changing the transverse argument.

\subsection{A fixed test space with a polynomial Waring budget}
The common test space contains pure powers in the $r$ variables, all degree-$m$ monomials on the first six variables, mixed binary monomials in selected pairs, and terms $x_jM_j$ for $j>6$, where the $M_j$ are distinct non-pure degree-$(m-1)$ monomials in the first six variables. Its purpose is twofold. It supplies independent coefficient coordinates to separate constructed functions, and it stays inside one Waring secant of polynomial order, regardless of coefficient degree. A degree-$m$ form in six variables is a sum of at most $\binom{m+5}{5}=O(m^5)$ pure powers over $\C$, by spanning of $\operatorname{Sym}^m\C^6$ by powers. Every binary degree-$m$ form has rank at most $m+1$ by the same elementary spanning argument. There are $O(r^2)=O(m^4)$ selected pairs, so their total cost is $O(m^5)$. For a term $x_jM_j$, a first derivative of a pure-power family gives a border-rank transfer at constant cost per pure-power summand of $M_j$. The coarse aggregate bound is $O(m^7)$, independent of $S$.

The construction works over the reduced closure of that secant. Independence may be proved by specialization to a convenient test point: a linear relation vanishing on the closure would vanish there. A leading-term computation at a formal perturbation parameter $\tau$ is not itself a nonzero-point statement; one chooses a nonzero value of $\tau$ at which the relevant nonzero minor remains nonzero. This specialization is made after fixing finitely many functions of one prescribed weight.

\subsection{A seven-vertex example of the projector mechanism}
The construction obtains matrix units from two rational endomorphisms whose leading values under $f=a+\tau H$ are a diagonal matrix $D_*$ and a zero-diagonal matrix $E_*$. For a concrete illustration, take a rooted binary tree with seven vertices: root $1$, children $2,3$, and grandchildren $4,5$ below $2$ and $6,7$ below $3$. Let $E_*$ be its symmetric adjacency matrix and let $D_*$ take three pairwise distinct values on the root, left children, and right children. Degree-two interpolation polynomials in $D_*$ project onto those three vertex classes. From $e_1$, adjacency followed by the left-child projector gives $e_2$; adjacency followed by the right-child projector gives $e_3$. Repeating with the appropriate child projector gives the grandchildren plus terms of smaller depth. Ordering by depth makes the seven resulting vectors triangular with diagonal coefficient one. Applying paths in reverse and inserting the rank-one root projector yields outer products of path vectors, hence all matrix units.

For a general tree on $h$ vertices the depth is $O(\log(2h))$. Thus words of that length span the matrix algebra for one explicit pair $(D_*,E_*)$, and maximal rank is open in the entries. A general leading pair has the same spanning property. This is why projector cost is logarithmic in $h$. The rational covariants $D',E'$ cost $O(m^2)$ powers of the basic invariant $I$ after denominators are cleared; a projector $J_i$ costs $O(m^2\log(2h))$. Patterns $(2,m-2)$ determine the diagonal part and patterns $(3,m-3)$ determine the off-diagonal part. Monomials using all six low variables provide the freely varying coordinates for a later leading-monomial test without altering this pair.
\subsection{Connected tensors and prescribed indices}
The tensor network in the unpadded proof has a simple invariant at the Fermat form: a connected component forces every index in that component to agree. With $A$ free upper and $b$ free lower legs, its leading value is
\begin{equation}\label{eq:connected-fermat}
 \sum_{i=1}^{h} e_i^{\otimes A}\otimes(e_i^*)^{\otimes b}.
\end{equation}
When $A=b+mk$ and $0\le b<m$, a network of $O(k+1)$ vertices realizes \eqref{eq:connected-fermat}. One explicit construction starts from an alternating path of lower and upper valence-$m$ vertices, attaches the extra upper vertices as leaves, and pairs opposite free legs until exactly $b$ lower legs remain. The graph is connected, so the Fermat value has a single common index. Multiple edges merely pair more legs; they do not alter that equality constraint. This explicit count matters because treating every one of the $A$ external legs separately would turn the polynomial width estimate into a much larger one.

Suppose an ordered tensor with prescribed upper indices has $A_i$ occurrences of index $i$ and total count $A_{\rm tot}$ divisible by $m$. For every $i$ let $b_i$ be the residue of $A_i$ modulo $m$. Build a component with $(A_i,b_i)$ legs and apply $J_i$ on one free upper leg. Its leading term forces that component's common index to $i$. The remaining $b'=\sum_i b_i$ free lower legs are joined to an auxiliary component with $(b',0)$ legs. Apply $J_1$ to select its index and pass its outgoing legs through $B'=I_h+E'$. Since the leading first column of $B'$ has no zero entry, every required join has nonzero coefficient. This produces the prescribed elementary upper tensor at leading order. The construction uses
\begin{equation}\label{eq:index-cost}
 O\bigl(1+A_{\rm tot}/m+h m^2\log(2h)+hm^3\bigr)
 =O\bigl(1+A_{\rm tot}/m+m^5\bigr)
\end{equation}
occurrences of the denominator-clearing invariant. The first term pays for connected vertices, the second for short projectors, and the last for at most $hm$ bridges. Equation~\eqref{eq:index-cost} is the quantitative replacement for applying a separately constructed matrix unit to each port.

The requested tensor becomes a highest-weight function only after contraction with a lower tensor carrying the alternating columns of a Young diagram. The lower tensor is nonzero on the test family already at the Fermat point because the pure powers and the $x_jM_j$ terms make the relevant contraction injective. Select a nonzero entry of that lower tensor and prescribe its complementary upper indices with the construction just described. On a general nonzero specialization of $\tau$, their contraction remains nonzero. This produces a single common residue multiplier of the requested weight, after clearing denominators by a rectangular power of $I$. It is important that this multiplier need not be independent of the particular residue shape; the abundant independent functions are supplied separately by the menus below.

\subsection{Menus, distinct monomials, and independence over low coefficients}
Fix a six-component vector $\delta$ of total $2m$ whose entries are nearly equal. A menu is a collection of complementary pairs $(\alpha,\delta-\alpha)$ of positive degree-$m$ exponent vectors. There are $\Omega(m^5)$ available pairs: vary five entries in intervals of length proportional to $m$, determine the sixth from the sum condition, discard pairs leaving that interval and identify a pair with its complement. This leaves a positive proportion of the integer points in a five-dimensional box. The proof takes $K=10000m^4$ disjoint menus, each with $R=\lfloor\sqrt m\rfloor$ pairs. Their total demand $KR=O(m^{9/2})$ is smaller than the available $\Omega(m^5)$ pool for large $m$.

Choose one pair in each menu and contract $2K$ copies of $f-f_0$ against an upper tensor prescribed to the resulting list of indices. At leading order in $\tau$ the outcome is a nonzero scalar multiple of
\begin{equation}\label{eq:menu-monomial}
 \tau^{2K}\prod_{a=1}^{K} z_{\alpha_a}z_{\delta-\alpha_a},
\end{equation}
where $z_\alpha$ is the freely varying mixed coefficient with exponent $\alpha$. The scalar is nonzero because the upper tensor routes exactly the indices chosen in the lower factors. It is independent of these freely varying coefficients: those coefficients do not enter the projector limits. All menu choices use a common rectangular width $J=O(m^6)$, since the total index counts $K\delta_i$ are fixed and the same denominator power clears every rational construction. Consequently functions arising from different choices may be compared in one highest-weight space.

Now take products of $l$ menu functions. At each menu, a multiset of $l$ choices among $R$ pairs has $\binom{l+R-1}{l}$ possibilities. The menus are disjoint, so the leading monomials \eqref{eq:menu-monomial} distinguish the combined choices. Thus the number of linearly independent products is at least
\begin{equation}\label{eq:menu-count}
 N_l=\binom{l+R-1}{l}^{K}.
\end{equation}
The independence is over the field of low coefficients, not merely over $\C$ after fixing them. To see this, form the matrix of the candidate functions in the monomial basis of the variables $z_\alpha$. The square minor selecting the distinct leading monomials has a nonzero lowest coefficient in $\tau$. Specialize $\tau$ away from zero without killing that minor. Since the low coefficients can be fixed on this slice while the $z_\alpha$ remain free, the minor is nonzero over the generic low coefficient field. This is the step that permits multiplication by a basis of $D_\beta$ low functions later.

For the tenth-power estimate, set $l=\lfloor S/(C_0m^{10})\rfloor$. The width budget ensures $2m+L+lJ\le S/r^2$, so all menu products fit into one available column height. The elementary inequalities $\binom{l+R-1}{l}\ge R$ and $\binom{l+R-1}{l}\ge l+1$ give
\[
 \log N_l\ge \frac K2\bigl(0.49\log m+\log(l+1)\bigr)
\]
for large $m$. Meanwhile $\log S\le11\log m+\log(l+1)$. Since $K=10000m^4$ and $r^2=m^4$, the exponent from the menus is strictly larger than the $10r^2\log S$ appearing in the upper bound. The constants have wide slack; their role is to make the inequality uniform over all coefficient degrees.
\subsection{From one height to simultaneous heights}
The tenth-power proof chooses a height $h$ at which many columns occur. If transverse area is $S$ and there are at most $r$ possible heights, then some height has at least $S/r^2$ columns. Paying for every residue correction and every menu at that single height requires a budget proportional to $m^{10}$. The eighth-power refinement avoids this bottleneck by distributing menus among heights. It uses one common test space, one perturbation of the Fermat form, and disjoint mixed-coefficient coordinates. Each height-specific projector condition is a nonempty Zariski-open condition in the same finite-dimensional parameter space, so finitely many such conditions hold simultaneously. Leading monomials still differ because menu monomials are not reused.

At height $h$, the improved residue construction starts with counts $A_i$ of required upper indices. For each $i>1$ choose two mixed components with exponent patterns $(t,m-t)$ on the pair $i,1$, with $t$ between $5$ and $m-5$, so their contribution cancels $A_i$ modulo $m$. Sums of two integers in that interval cover all residue classes for large $m$. A directed cycle through the $h$ index groups contributes $m$ ports to each group: one factor uses four ports from its source and $m-4$ from its target. Each group now has a multiple of $m$ ports, and its connected upper tensor needs no large remainder bridge. A projector on one port selects group one; cycle factors propagate the forced value around the cycle. The prescribed tensor is the unique leading assignment compatible with propagation. This reduces the residue width to
\begin{equation}\label{eq:shared-residue}
 L=O(m|\rho|+m^4)
\end{equation}
for a residue diagram $\rho$, with $L$ divisible by $2m$ after clearing denominators.

The menus at height $h$ cost $J_h=O(m^2K_h+m^4)$ for $K_h$ menus. The total budget is estimated globally. First reduce residue columns modulo $2m$, producing at most $2mr^2=2m^5$ boxes. Partition their columns into groups of at most $m$ whose areas are divisible by $m$: among the first $m$ partial sums of column heights, two have the same residue, so remove a consecutive group and repeat. Each group has at most $mr=m^3$ boxes. Assign these groups and batches of $m$ menus as items to heights with available columns. Charge a residue group of area $a$ a budget proportional to $ma$, and a menu batch $O(lm^3)$. The sum of charges, including overhead $O((1+l)m^4)$ at each used height, is $O((1+l)m^6)$.

After residue removal, available columns at heights at least six number at least $S/r-2mr$. With $l=\lfloor S/(C_0m^8)\rfloor$, the leading term is $lC_0m^6$. For large $C_0$ it exceeds all item charges and possible loss from a greedy allocation. At each height, pay overhead, pack items until the next will not fit, and continue. Unused capacity after overhead is smaller than the largest item at that height; summing this waste still costs only $O((1+l)m^6)$. This is why a global eighth-power budget is feasible although no single height has enough columns for the earlier construction.

Completed menus yield $\binom{l+R-1}{l}^K$ independent transverse functions, now with $K=10000m^4$ distributed across heights. Remaining column counts are multiples of $2m$ and Fermat-nonvanishing invariants fill them. Multiply by the common residue correction and the $D_\beta$ low basis. The leading-monomial minor stays nonzero because all multiplying factors are common and nonzero on the irreducible test space. This completes the upper-versus-lower comparison with $S^{12r^2}$ as upper target and $m^8$ as threshold scale.

\subsection{Three numerical checkpoints}
The argument is easy to misread if width, coefficient degree, and secant order are conflated. These checkpoints record their roles.
\begin{center}\begin{tabular}{@{}lll@{}}\toprule
Quantity & Source & Role \\ \midrule
$O(m^7)$ & fixed test space & Waring secant order \\
$J=O(m^6)$ & one menu selection & rectangular width \\
$L=O(m|\rho|+m^4)$ & residue correction & rectangular width \\
$K=10000m^4$ & independent menus & logarithmic count exponent \\
$l=\lfloor S/(C_0m^8)\rfloor$ & repetitions & scales with tail area \\ \bottomrule
\end{tabular}\end{center}
The test space is fixed before $S$, while widths are paid from partition columns. The count in \eqref{eq:menu-count} grows with $S$ without enlarging the underlying Waring secant. This separation of resources is the central quantitative idea.

\section{An explicit tenth-power bound for the unpadded comparison}\label{sec:repunpaddedquant}

Adopt the notation of \hyperref[sec:repunpadded]{the unpadded multiplicity proof}. In its theorem one may take a Waring secant of order
\[
                            s=\lceil C m^{10}\rceil
\]
for an absolute $C$, uniformly in the ambient dimension, coefficient degree and partition. In particular the same order works for homogeneous matrix powering by diagonal substitution.

The proof amortizes the construction of matrix units over many specified tensor entries. All assertions below are for sufficiently large $m$. Increasing $C$ covers the remaining finite range by spanning in $r=m^2$ variables. As in the linked proof we reduce to these $r$ variables and set $S=\sum_{i\ge6}\lambda_i$.

\subsection{Bookkeeping}\label{sec:repunpaddedquant-1}

When $S\le C_0m^{10}$, the derivative argument of the \hyperref[sec:repunpadded-1]{initial reduction} gives the full ambient multiplicity at order $S+\binom{m+4}{4}$. The constant $C_0$ will be fixed sufficiently large. Otherwise assume $M_{Z_p}(\lambda)>0$ and use the \hyperref[sec:repunpadded-2]{low-factor bound}. The bound $B$ on generator degrees can be taken at most $m^{60}$ for large $m$. Indeed after compressing the multiplicity spaces the dimension is $O(m^9)$, by summing $\binom{j+4}{4}^2$ up to $m$ and adding the auxiliary exterior powers. The action entries on $\mathrm{SL}_5$ have degree at most $4m$, using cofactors for the inverse. The representation is faithful because the standard module was adjoined. By \href{https://sites.lsa.umich.edu/hderksen/wp-content/uploads/sites/614/2018/05/A.I.a.7.pdf}{Derksen, Theorem 1.1 and Proposition 1.2} the null-cone degree is at most $5(4m)^{24}$ and the generator bound is $O(m^{57})$.

Thus we have partitions $\lambda=\beta+\eta$ as there, $\beta$ of height at most five, with
\[
 M_{Z_p}(\lambda)\le D_\beta (2mBS+1)^{r^2+5}
                 \le D_\beta S^{10r^2}.
\]
Here $D_\beta$ is the full multiplicity on the first five variables. Some height $6\le h\le r$ occurs in $\eta$ at least $S/r^2$ times. Use the test space $\mathcal L$ and $U$ of the \hyperref[sec:repunpadded-3]{test-family construction} for this $h$. This test space lies on a secant of order $O(m^7)$. Indeed the six-variable part uses $O(m^5)$ powers by spanning, the $O(r^2)$ binary monomials each use $O(m)$, and each $x_j M_j$ with $j>h$ uses at most $O(m^5)$ powers by expressing $M_j$ as a sum of $O(m^5)$ powers and taking a first derivative for each (border rank at most two per summand). Even counting the last $r$ terms separately suffices.

Use the invariant $I$ and upper tensor $P=dI/(2I)$ there, with $I$ of determinant character $2m$ and $I(a)=1$ at the Fermat form $a$. Each occurrence of $P$ costs at most one power of $I$ in clearing denominators. A scalar contraction invariant under $\mathrm{GL}(U)$ with no external slots therefore becomes a rectangular highest-weight polynomial of width $2m b$ after multiplication by $I^b$ clearing all such denominators.

\subsection{Cheap projectors at a test point}\label{sec:repunpaddedquant-2}

Use the rational tensors $f_0,D,E$ of the \hyperref[sec:repunpadded-4]{endomorphism construction}, where $f=F|_U$. For
\[
                           f=a+\tau H
\]
take $H$ supported on the mixed binary monomials of that section and also on monomials using \textbf{all six} first variables. Then
\[
 f-f_0=\tau H+O(\tau^2),\qquad
 (D',E')=\tau^{-m}(D,E)
\]
has a finite leading pair $(D_*,E_*)$ at $\tau=0$, exactly the matrices computed in that section. The first-order argument there applies because the extra monomials also have neither trivial diagonal root character nor any term with $m-1$ equal indices. They do not affect the pair of leading matrices, which reads only binary components.

For fixed nonzero $\tau$ the normalization here is just scalar multiplication of covariants. We shall specialize at a common nonzero $\tau$ after taking leading terms. Each of $D',E'$ costs $O(m^2)$ occurrences of $P$. The leading pair ranges densely over pairs consisting of a diagonal matrix and a matrix with zero diagonal. Indeed the independent entries $H_{i^2 j^{m-2}}$ give arbitrary general row sums of $m$th powers on the diagonal, with all these entries nonzero, and $H_{i^3 j^{m-3}}$ then give arbitrary off-diagonal entries.

Words of length $O(\log(2h))$ span the full matrix algebra for a general such leading pair. To prove this open condition, use a breadth-first binary tree on $h$ vertices. Let the diagonal distinguish root, left children and right children by three scalar values, and let the second matrix be the symmetric adjacency matrix. The three coordinate projectors are quadratic polynomials in the diagonal. Starting at the root, successive applications of adjacency followed by the prescribed child projector give a vector reaching the prescribed endpoint with coefficient one and no other vertex of that depth. A walk attaining this depth has to descend at every step. The resulting vectors, including the root, are a triangular basis. Outer products of them are words or linear combinations of words of the stated length, by inserting the root projector and reversing the words on the other side.

Fix the binary components generally so that this spanning property holds and $I_h+E_*$ has every entry nonzero, writing $I_h$ for the identity matrix. For each $i$ choose a linear combination $J_i$ of short words in $D',E'$ with leading value the projector to $e_i$. Its cost in powers of $I$ is $O(m^2\log(2h))$. Write $B'=I_h+E'$ for a matrix of cost $O(m^2)$ whose leading entries are all nonzero. These leading values are constant as the six-variable mixed components vary.

\subsection{Prescribing many upper indices at once}\label{sec:repunpaddedquant-3}

A connected network of copies of $P$ and $f$ with $A$ free upper and $b$ free lower indices has leading value
\[
                   \sum_{i=1}^h e_i^{\otimes A}\otimes(e_i^*)^{\otimes b}
\]
when it has free ports, by equality of all indices at the Fermat form. For $0\le b<m$ and $A=b+mk$, $k\ge0$, it needs only $O(1+k)$ vertices. Indeed take $k+3$ lower and $2k+3$ upper vertices of valence $m$. Use an alternating path with equal numbers of both sides, attaching the extra $k$ upper vertices as individual leaves on distinct lower vertices. There are at least $m$ free lower indices left for large $m$. Pair further opposite free indices arbitrarily until $b$ lower indices remain. Multiple edges are permitted.

For any specified list of $A_{\rm tot}$ upper indices with $m\mid A_{\rm tot}$ we may consequently produce a rational upper tensor whose leading value is a nonzero multiple of the requested elementary tensor. When $A_{\rm tot}=0$ take the constant one. Otherwise let $A_i$ count the times $i$ is requested and let $b_i$ be its remainder modulo $m$. For every $A_i>0$ use the above connected tensor with counts $(A_i,b_i)$, applying $J_i$ to one free upper port. At leading order all its indices now have value $i$.

If $b'=\sum b_i>0$, use a further connected tensor with counts $(b',0)$, selecting index one by $J_1$ on one port. Pass each of these $b'$ upper outputs through $B'$ and pair with the free lower ports of the other tensors. This gives a nonzero leading coefficient by the nonzero first column of $I_h+E_*$. The remaining upper ports are ordered as requested. The total cost in powers of $I$ is
\[
 O\!\left(1+A_{\rm tot}/m+h\,m^2\log(2h)+hm^3\right)
                         =O(1+A_{\rm tot}/m+m^5).
\]
Indeed the last term pays for $b'<hm$ bridges. Each network uses tensorial operations and thus transforms covariantly. Internal indices will cancel in all applications.

\subsubsection{Small residues}

Reduce the column counts of $\eta$ modulo $2m$, giving $\gamma$ of size at most $2mr^2=2m^5$, divisible by $m$. As in the \hyperref[sec:repunpadded-6]{residue construction} alternate its columns and apply the map
\[
              v\mapsto F(v,-,\ldots,-)|_U
\]
on all slots. The resulting lower tensor is nonzero already at $f=a$ if the remaining terms of $F$ include the $x_j M_j$ with nonzero coefficients for $j>h$ and otherwise just the extra pure powers. Indeed these choices give an injective map. Select a nonzero entry, and pair with the upper tensor just constructed for that list of $(m-1)|\gamma|$ indices. This is nonzero for general nonzero $\tau$ along the chosen perturbation. Under upper triangular substitution the external alternating slots give the weight $\gamma$ exactly as in the linked proof. Clearing denominators gives weight $\gamma+(L^h)$ with $L=O(m^6)$ a nonnegative multiple of $2m$. Only the existence of this nonzero common multiplier on $\mathcal L$ is needed.

\subsection{Many independent functions for one common width}\label{sec:repunpaddedquant-4}

Take $K=10000m^4$ and $R=\lfloor\sqrt m\rfloor$. Prepare $K$ disjoint menus each containing $R$ complementary pairs of degree-$m$ monomials in the first six directions. More explicitly fix $\delta$ with six nearly equal entries totaling $2m$, and each pair is $(\alpha,\delta-\alpha)$ in exponent notation, both with all entries positive. There are $\Omega(m^5)$ such disjoint pairs by varying each of the first five entries near $m/6$ within $m/100$, taking the last to make the sum $m$, deleting a possible fixed point and identifying complementary pairs. Since $KR=o(m^5)$ there are enough. Write $z_\alpha$ for the corresponding mixed component of the polarization of $H$.

Pick one pair per menu. Use $2K$ copies of $f-f_0$, prescribing to each copy the list of indices for its chosen monomial. Pair all these lower slots at once with the upper tensor from the \hyperref[sec:repunpaddedquant-3]{upper-tensor construction}. The counts are $K\delta_i$ for $i\le6$ and zero otherwise. Its leading term, including all lower factors, is
\[
                 c\,\tau^{2K}\prod_{\text{menus}}
                           z_\alpha z_{\delta-\alpha},
                 \qquad c\ne0.
\]
Here $c$ is independent of the varying six-variable mixed components. The $2K$ lower copies cost $O(Km)$ powers of $I$, and the upper tensor costs $O(K+m^5)$. Hence all selections can be multiplied by the \textbf{same} power of $I$, producing polynomials of one rectangular weight $(J^h)$ with $J=O(m^6)$ divisible by $2m$. The leading terms are unchanged as $I(a)=1$.

Fix any positive integer $l$. Products of $l$ such functions give at least
\[
                       \binom{l+R-1}{l}^K
\]
independent functions \textbf{over the field of the low coefficients} on $\mathcal L$. Indeed the multiset of $l$ choices can be prescribed independently per menu. Select one product per list. Their leading monomials in the $z_\alpha$ differ because the menus are disjoint. These $z_\alpha$ each involve the sixth variable. With the other entries fixed as above, the matrix of coefficients in the $z_\alpha$ has a maximal square minor with nonzero leading term in $\tau$, by taking precisely those distinct monomials as columns. Specialize $\tau$ to a nonzero value at which this minor is nonzero. All low coefficients are fixed on this slice. Full row rank at this specialization implies full row rank over the generic low coefficient field by expanding the functions in the remaining independent coordinates on $\mathcal L$. The linear substitutions of the varying components by $\tau z_\alpha$ on this slice do not affect this implication. Scalars in the covariants may depend on the chosen specialization. We require only existence for each weight.

\subsection{Width and counting}\label{sec:repunpaddedquant-5}

Choose the constant $C_0$ sufficiently large and set $l=\lfloor S/(C_0m^{10})\rfloor\ge1$. Then
\[
                      2m+L+lJ\le S/r^2 .
\]
As in the \hyperref[sec:repunpadded-7]{final comparison} remove $\gamma$ and all the $L+lJ$ columns of height $h$ from $\eta$. Fill the remaining multiples of $2m$ at each height with powers of its Fermat-nonvanishing invariant. These common factors and the common residue multiplier preserve independence on $\mathcal L$. Multiply also by a basis of the $D_\beta$ low functions, independent since all five-variable coefficients are free. The resulting functions have the requested weight $\lambda$.

The binomial coefficient is at least both $R$ and $l+1$. Its logarithm is therefore at least $(0.49\log m+\log(l+1))/2$ for large $m$, whereas $\log S\le11\log m+\log(l+1)$. Thus the constructed multiplicity is strictly greater than $D_\beta S^{10r^2}$. The test family is contained in the claimed secant, proving the bound.

\section{Simultaneous heights give an eighth-power unpadded comparison}\label{sec:repshared}

In \hyperref[sec:repunpaddedquant]{the quantitative unpadded theorem} one can take
\[
                             s=\lceil C m^8\rceil .
\]
Thus every orbit of an individual degree-$m$ form on at most $m^2$ variables is dominated in all coordinate-ring multiplicities by this Waring secant, and by the corresponding homogeneous matrix-powering orbit closure in the appropriate ambient space. We retain complex coefficients. The proof uses the constructions in the linked theorem and the \hyperref[sec:repunpadded]{underlying unpadded proof}.

Again use $r=m^2$, assume $m$ large and take $S>C_0m^8$, since for smaller $S$ the low-direction derivative argument suffices. For bounded $m$ use spanning in $r$ variables and enlarge $C$. The \hyperref[sec:repunpaddedquant-1]{quantitative bookkeeping} gives
\[
                         M_{Z_p}(\lambda)\le D_\beta S^{12r^2}
\]
when the multiplicity is positive, since $B\le m^{60}$ and $S>m^8$. Write $\lambda=\beta+\eta$ as there. For the numbers $c_h$ of columns of $\eta$ at heights $6\le h\le r$ we have
\[
                    \sum_{h=6}^r c_h\ge S/r .
\]

Use a common test space containing all of the spaces $\mathcal L$ in the \hyperref[sec:repunpadded-3]{unpadded test-family construction}. Include all pure powers of single coordinate variables, all monomials on the first six variables, all mixed binary monomials in any two of the $r$ variables, and $x_j M_j$ for $j>6$ with distinct non-pure degree-$(m-1)$ monomials $M_j$ in the first six variables. This is contained in a Waring secant of order $O(m^7)$ as before, since whole binary forms cost at most $m+1$ powers each.

\subsection{A cheaper residue construction}\label{sec:repshared-1}

At any chosen $h\ge6$ consider any diagram $\rho$ of at most $r$ rows and size divisible by $m$. We can realize $\rho+(L^h)$ nontrivially on the common test space with $L$ divisible by $2m$ and
\[
                           L=O(m|\rho|+m^4).                 \tag{E1}
\]
As in the \hyperref[sec:repunpaddedquant-3]{quantitative upper-tensor construction}, it suffices to prescribe $(m-1)|\rho|$ upper indices at leading order in the perturbation $f=a+\tau H$. We need cost $O(|\rho|+m^3)$ in powers of the invariant $I$.

Set the binary mixed components of $H$ as follows, using the cyclic order of the $h$ indices.

\begin{itemize}
\item Choose the components with exponents $(2,m-2)$ so the leading $D_*=\lim_{\tau\to0}\tau^{-m}D$ is the first coordinate projector. By the row-sum formula one may set just $H_{1^2 2^{m-2}}=1$ in this list.
\item Among components with exponents $(4,m-4)$ in this order, set $H_{i^4 j^{m-4}}=1$ exactly when $j$ is the successor of $i$, zero otherwise.
\item Set all components with exponents between $5$ and $m-5$ on the pair of indices $i,1$ for $i>1$ to one. Use zero elsewhere.
\end{itemize}

The formula $f-f_0=\tau H+O(\tau^2)$ holds as before, since no perturbation term has $m-1$ equal indices. The three lists are disjoint for large $m$. For (E1) the test point may depend on $h$.

Let $A_i$ be the count of the requested index $i$. For each $i>1$ choose two integers in $[5,m-5]$ whose sum is $-A_i$ modulo $m$, possible since the interval of sums covers all residues for large $m$. For each such integer $t$ plan one copy of $\tau^{-1}(f-f_0)$ receiving $t$ ports from group $i$ and $m-t$ from group one. Plan also one copy per directed cycle edge receiving four ports from its source and $m-4$ from its target. Thus each group supplies $m$ ports to cycle edges. Its total count of ports, including the requested $A_i$ outputs, is now divisible by $m$, also for group one by the total count.

For each group use the connected upper tensor of the \hyperref[sec:repunpaddedquant-3]{quantitative upper-tensor construction} with this many ports and no lower ports. At leading order all indices in that group are equal. Apply $\tau^{-m}D$ to one outgoing cycle port of group one, forcing the value one there. Contract according to the plan. The cycle factors force successive groups to take exactly their own indices, and the remaining factors have nonzero value there. Thus the requested upper tensor is obtained at leading order. The connected tensors cost $O(|\rho|+h)$ occurrences of $P$ altogether, the factors $f-f_0$ cost $O(hm)$, and the single projector costs $O(m^2)$. This proves the required budget since $h\le m^2$. As before, pair with the lower tensor for the columns of $\rho$ using a nonzero entry at Fermat, specialize $\tau$ and clear denominators. This proves (E1).

\subsection{Sharing the menus}\label{sec:repshared-2}

Use $K=10000m^4$, $R=\lfloor\sqrt m\rfloor$ and the same disjoint menus of complementary pairs as in the \hyperref[sec:repunpaddedquant-4]{quantitative menu construction}. Distribute the menus in batches of $m$ among heights $6\le h\le r$, writing $K_h$ for the number at height $h$. The construction at each used height costs a common rectangular width
\[
                         J_h=O(m^2K_h+m^4)                 \tag{E2}
\]
divisible by $2m$. Indeed the upper index counts $K_h\delta_i$ are all divisible by $m$. Thus the connected tensors need $O(K_h+1)$ copies of $P$ and at most six short projectors of cost $O(m^2\log m)$ each, with no remainder transfers. The $2K_h$ copies of $f-f_0$ cost $O(mK_h)$. Multiply the denominator bound by $2m$ for (E2).

Use one common perturbation of the full Fermat form, taking binary entries general so the short projector argument holds for the restrictions at \textbf{every} used height. Each individual condition is dense open in the full binary data, so this is possible. Include the same freely varying six-variable mixed entries in all restrictions. The leading monomial argument therefore applies to the combined product exactly as at one height, since no menu monomial is repeated. For
\[
                         l=\lfloor S/(C_0m^8)\rfloor
\]
repetitions this supplies $\binom{l+R-1}{l}^K>S^{12r^2}$ functions independent over the low coefficient field, using $lJ_h$ columns at each used height. The counting and specialization argument is that of the \hyperref[sec:repunpaddedquant-4]{menu construction} and \hyperref[sec:repunpaddedquant-5]{counting argument}, using $\log S\le9\log m+\log(l+1)$. The specialization justifying (E1) need not be shared since residue multipliers only need to be nonzero on the irreducible common test space.

\subsection{Allocation and completion}\label{sec:repshared-3}

First remove the residue $\gamma$ of the column counts of $\eta$ modulo $2m$ at all heights. It has at most $2mr^2=2m^5$ boxes and size divisible by $m$. Partition its columns into groups of at most $m$ columns, each group having area divisible by $m$. Indeed among any $m$ columns the partial sums of heights including zero repeat a residue. Remove that consecutive group and iterate, keeping the final shorter remainder together. A group has at most $mr=m^3$ boxes.

Treat these groups and the batches of $m$ menus as items. Charge a group of area $a$ a budget $A ma$ and a menu batch a budget $A l m^3$, for a sufficiently large absolute $A$. At each height reserve also $A(1+l)m^4$ units of overhead. If any set of items is assigned to one height, apply (E1) once to the union of the assigned groups and (E2) once to all its menus. Their widths fit the budget including overhead.

The available columns of heights at least six after the residue removal total at least $S/r-2mr$. Total item budgets and all overheads are $O((1+l)m^6)$. Moreover each single item costs $O((1+l)m^4)$, so wasting that many columns at every height still costs only $O((1+l)m^6)$. Since $S/r\ge l C_0m^6$, a sufficiently large $C_0$ permits the allocation. Explicitly, visit heights in order, skipping those unable to pay the overhead, and fill after overhead until the next item does not fit. The unused capacity is bounded by the largest item at each visited height after overhead.

The unfilled column counts are multiples of $2m$. Complete them by the earlier Fermat-nonvanishing invariants, and multiply by the basis of $D_\beta$ low functions, exactly as in the quantitative proof. All common multipliers are nonzero on the test space. We obtain more than $D_\beta S^{12r^2}$ independent functions of weight $\lambda$, as required.

\section{Packed columns: a local proof of the leading-term argument}\label{sec:packedlocal}

This section isolates the noncancellation step used in the packed multiplicity comparison. It describes the combinatorial data, gives a small worked packet, and proves the leading-coefficient and independent-product statements. All functions are over $\mathbb C$. A box means a box beneath the first row of a Young diagram; row $i$ corresponds to the transverse coordinate $y_i$.

\subsection{The packet data and a worked example}

Let $\nu$ be a partition with at most $r$ rows, formed by selecting columns from the target tail $\mu$. A packet consists of $2j$ consecutive columns of a common height $h$, split into two halves of $j$ columns; $j$ is even. Each packet has $B_h$ pairwise disjoint blocks of row indices. A pair consisting of a packet and one of its blocks is a \emph{site}. Write $\mathcal P$ for the set of sites and $P=|\mathcal P|$. Each site has a menu of $R$ ordered pairs $(\alpha,\beta)$ of degree-$j$ monomials in the variables of its block. Across each menu, $\alpha\beta$ is constant. Every monomial used in every menu is distinct, even between sites. Each row-variable exponent in a menu monomial is at most $j/2$.

For one choice of menu entry at every site, mark one box of its block in every column of the packet. Across the first $j$ columns the marked rows have multiset $\alpha$; across the last $j$ they have multiset $\beta$. Give the marked boxes in each half-packet and block one label. Thus a site has two marked labels, each of capacity $j$. Throughout, the capacity of a label means its number of positions in nonsingleton columns; for marked and anchor labels these are precisely its boxes beneath the first row. All unmarked boxes will receive anchor labels. Since $\alpha\beta$ is fixed, the number $A_i$ of unmarked boxes in row $i$ is independent of all menu choices.

For a finite model, take one packet with two six-row blocks and $j=6$. This illustrates the local sign mechanism; the quantitative construction chooses $j$ and $h$ in different ranges. In the first block choose
\[
 \alpha=y_1^2y_2y_3y_4y_5,
 \qquad \beta=y_2y_3y_4y_5y_6^2,
 \qquad \alpha\beta=\prod_{i=1}^{6}y_i^2,
\]
and shift indices by six in the second block. Marked rows can be arranged as follows:
\[
\begin{array}{c|cccccc|cccccc}
 &1&2&3&4&5&6&7&8&9&10&11&12\\ \hline
 \text{block }1&1&1&2&3&4&5&2&3&4&5&6&6\\
 \text{block }2&7&7&8&9&10&11&8&9&10&11&12&12
\end{array}                                                    \tag{P1}
\]
Each row is marked twice and has ten unmarked boxes in this packet. Swapping the two marked labels of the first half between the two blocks exchanges two positions in each of columns $1,\dots,6$. Its column-alternation sign is $(-1)^6=+1$. A different permutation in just one column cannot contribute: a marked label would then collect variables from two disjoint blocks, whereas every degree-$j$ test monomial is supported in one block. This is the parity mechanism used with many blocks.

The exponent bound gives, in every row,
\begin{equation}\label{eq:packedAi} A_i\ge\nu_i/2.\end{equation}
Indeed that row is marked at most $j/2$ times in each half of a packet, out of $2j$ available boxes.

\subsection{Anchors and their capacities}

\begin{lemma}[Anchor layout]\label{lem:anchorlayout}
Assume $W=|\nu|$ satisfies $W/r^2\to\infty$, all rows of $\nu$ are among the first $r$, and $j=o(r)$. For sufficiently large $r$, the unmarked boxes can be partitioned into at most $2r$ anchor labels with pairwise distinct capacities greater than $j$. Each anchor either lies in one row, or lies in two rows $i<i'$, where $i'$ has fewer than $40r$ unmarked boxes and the boxes taken from row $i$ are in columns too short to reach row $i'$.
\end{lemma}

\begin{proof}
Call a row short if $0<A_{i'}<40r$. For every short row choose a distinct target capacity in $[41r,42r]$, label all its unmarked boxes, and add enough unmarked boxes from one donor row to attain the target. There are at most $r$ targets. At any stage the unassigned unmarked area is at least $W/2-42r^2$ by \eqref{eq:packedAi}. For large $r$ this exceeds $200r^2$, so some row has at least $200r$ available unmarked boxes. Take its rightmost available boxes. Since $\nu_{i'}\le2A_{i'}<80r$, more than $120r$ of the donor's available boxes are beyond column $\nu_{i'}$; the requested number is at most $42r$. Thus every borrowed box is in a column too short to reach row $i'$. The donor precedes the short row because its length is at least $200r$, while the short row has length below $80r$.

Every remaining nonempty row has $a\ge40r$ unmarked boxes. Split these into two anchors of capacities $b,a-b\ge r$, different from one another and from all earlier capacities. There are $a-2r+1\ge38r+1$ candidates for $b$. At most $4r$ are forbidden by the at most $2r$ existing capacities, and at most one by $b=a-b$. A choice remains. There are at most two anchors per row, and all capacities exceed $j$ for large $r$.
\end{proof}

For an anchor $a$, let $M_a$ be the product of the row variables $y_i$ over its boxes. If it uses a short row and a donor row, the exponent of the short-row variable in $M_a$ equals exactly the number of its boxes in the short row. No borrowed position can receive that variable in its alternating column, since that column does not contain the short row. This forces short-row variables into their assigned positions; donor-row variables then occupy the borrowed positions. An anchor confined to one row is forced likewise.

\subsection{Highest-weight functions and a common determinant family}

Add a first-row box above each column of $\nu$, give these boxes fresh labels in groups of at most $j-1$, and add singleton columns until every label occurs exactly $n$ times. This is possible when $W<n$. There are $2P$ marked labels, at most $2r$ anchors, and at most $4P+1$ first-row labels. Under $K\le P<K+r$ their total $D'$ is at most $8K$ for large $r$. For a menu choice $\sigma$ at all sites, alternate the basis vectors in each column and contract all boxes carrying one label with one copy of the input symmetric $n$-tensor. Call the resulting polynomial $H_\sigma$. Its weight, once nonzero, has tail $\nu$ and coefficient degree $D'$. The first-row labels have capacity below $j$, marked labels have capacity $j$, and anchors have pairwise distinct capacities above $j$.

Let $\Gamma$ be the union of all menu monomials; use independent variables $z_a$ for anchors and $x_\gamma$ for $\gamma\in\Gamma$. Evaluate every $H_\sigma$ on the common family
\begin{equation}\label{eq:packedF}
 F=t^n+\sum_a z_a t^{n-b_a}M_a
          +t^{n-j}\sum_{\gamma\in\Gamma}x_\gamma\gamma.
\end{equation}
Its leading coefficient is one. The family lies in the full determinant orbit closure $\Omega_n$ if
\begin{equation}\label{eq:packedverts}
 1+\sum_a b_a+j|\Gamma|\le n.
\end{equation}
Indeed put $t$ on the diagonal of an $n\times n$ matrix and choose a central vertex. For each summand of transverse degree $s$, add a directed cycle of length $s$ through the center, with its other vertices private. Place the linear factors of its monomial on the edges and its signed coefficient on one edge. A determinant permutation can select at most one such cycle, so the determinant is exactly $F$. The actual vertex count is $1+\sum(s-1)$, bounded by \eqref{eq:packedverts}. A cycle of length one is a loop in the center's diagonal entry. The matrix entries give a possibly singular linear substitution of the generic determinant, hence a point of its full orbit closure. In the quantitative construction $\sum_a b_a\le W$, $|\Gamma|\le2PR$, and $1+W+2jPR=o(r^{5/2})\le n$ after increasing the absolute constant.

\subsection{A lexicographic proof of noncancellation}

Order the anchor variables $z_a$ by decreasing capacity $b_a$ and their exponent vectors lexicographically. For a coefficient after restriction to \eqref{eq:packedF}, write $[z^{\mathbf e}]H_\sigma(F)$. The next proposition is the precise leading-term statement.

\begin{proposition}[Leading anchor coefficient]\label{prop:packedlead}
For every menu choice $\sigma$, the lexicographically largest $z$-exponent vector in $H_\sigma(F)$ is the all-ones vector, and
\begin{equation}\label{eq:packedlead}
 [\prod_a z_a]H_\sigma(F)
   =c_\sigma\prod_{p\in\mathcal P}
                 x_{\alpha_{p,\sigma(p)}}x_{\beta_{p,\sigma(p)}} ,
       \qquad c_\sigma\in\mathbb C^\times.
\end{equation}
With the standard column orientation and positive symmetric-tensor normalization, $c_\sigma$ has one common sign for all $\sigma$.
\end{proposition}

\begin{proof}
One label uses one copy of $F$, so it can supply at most one test summand. Singleton columns supply only $t$. A transverse term of degree $s$ can be assigned to a label only if the label has at least $s$ boxes in nonsingleton columns. The largest-capacity anchor is the only label with enough capacity for its term, so its $z$ exponent is at most one. If that term is selected, remove its occupied label and repeat in decreasing capacity order. At each stage labels of greater capacity are already occupied and labels of smaller capacity cannot receive the current term. Thus the lexicographic exponent vector is at most the all-ones vector, and attaining it forces every anchor term to its own label. First-row labels then take pure $t$, since their capacities are below $j$.

Now take a contribution to the all-ones coefficient. Each short-row factor of $M_a$ must occupy its short-row box by Lemma~\ref{lem:anchorlayout}; its donor-row factors then occupy the borrowed positions. A one-row anchor is forced in the same way. Therefore every unmarked position has its prescribed row vector. The only positions remaining in each packet are the marked positions, and each marked label receives a degree-$j$ transverse term from \eqref{eq:packedF}.

Fix a half-packet. A test monomial is supported in exactly one of its disjoint blocks. A marked label has one position in every column of the half-packet. To receive such a monomial, all $j$ row variables assigned to it must come from one block. Each column has exactly one available marked position in each block. Thus the marked labels are assigned to blocks by a single permutation repeated in every column. A different permutation in one column would give some label variables from two blocks and could not contribute. Within a block, the marked row positions over the half-packet have multiset $\alpha_{p,\sigma(p)}$ or $\beta_{p,\sigma(p)}$. The label assigned there must take the corresponding $x$-monomial. Every surviving term consequently has exactly the $x$-monomial in \eqref{eq:packedlead}; disjointness of menus rules out a second site yielding that same monomial.

Compare a surviving term's column-alternation sign with the assignment keeping each marked label in its own block. A block permutation $\pi$ contributes its sign in each of the $j$ columns, so its relative sign is $(\operatorname{sgn}\pi)^j=+1$. The remaining placements are forced. Symmetrizing tensor slots gives positive rational factors. Identity permutations contribute and all contributions to \eqref{eq:packedlead} have the same sign. Hence $c_\sigma\ne0$, and the all-ones vector is attained.
\end{proof}

Evenness of $j$ is a sufficient noncancellation device; the argument does not imply that odd packets vanish. Disjoint menus are needed for the independence count, not for existence of a single highest-weight function.

\subsection{Counting independent products}

\begin{proposition}[Packed product count]\label{prop:packedcount}
Fix $l\ge1$. Under the hypotheses above, there are at least
\begin{equation}\label{eq:packedcount}
 \binom{l+R-1}{l}^{P}
\end{equation}
linearly independent products of $l$ functions $H_\sigma$ on $\Omega_n$. All have tail $l\nu$ and coefficient degree $lD'$.
\end{proposition}

\begin{proof}
At each site $p$, choose a multiset of $l$ entries from its $R$-entry menu. It has $\binom{l+R-1}{l}$ possibilities. Distribute the selected entries at each site arbitrarily among the $l$ factors. Sites are independent, so every list of site-multisets is realized by a product $\prod_{a=1}^lH_{\sigma_a}$. By Proposition~\ref{prop:packedlead}, the lexicographically leading anchor monomial is $\prod_a z_a^l$, and its coefficient is a nonzero scalar times the product of the selected $x_\alpha x_\beta$ over all factors and sites. All menu monomials are distinct. Hence this $x$-monomial determines the multiset at every site. Different lists give distinct monomial leading coefficients, so the resulting functions are linearly independent on the common determinant family. They are therefore independent in $\mathbb C[\Omega_n]$. Their weights and degrees add under multiplication.
\end{proof}

For completeness, the asymptotic count used in the main theorem has slack. Put $P\ge100000r^2$, $R=\lfloor r^{1/100}\rfloor$, $l=\lfloor U/U_0\rfloor\ge1$, and $U_0=C_0r^{5/2}$. For sufficiently large $r$, $R\ge r^{0.009}$ and
\[
 \log\binom{l+R-1}{l}
  \ge\max\{\log R,\log(l+1)\}
  \ge\frac{0.009\log r+\log(l+1)}2.
\]
The first lower bound follows by retaining the $R$ constant multisets and the $l+1$ multisets using only two fixed menu entries. Also $\log(U+1)\le3\log r+\log(l+1)$ once $C_0$ is fixed. Multiplying by $P$ makes the logarithm of \eqref{eq:packedcount} strictly larger than $24r^2\log(U+1)$. This exceeds the padded-side dimension bound in the large-$U$ branch. The rest of the main proof multiplies by one nonzero residual-tail function and then by the leading coefficient of $t^n$; multiplication is injective because $\mathbb C[\Omega_n]$ is a domain. This restores the desired partition and coefficient degree without losing any of these independent functions.

\subsection{Where the quantitative hypotheses enter}

The previous propositions are finite statements. Here we identify exactly how the large-parameter choices supply their hypotheses. Set $K=100000r^2$, $R=\lfloor r^{1/100}\rfloor$, $j_0=2\lceil10\log r\rceil$, and $q=2j_0$. In the short-height case $6\le h<q$, use $j=6\lceil r^{9/20}\rceil$ and one six-row block per packet. In the long-height case $h\ge q$, use $j=j_0$ and $B_h=\lfloor h/q\rfloor$ disjoint blocks of $q=2j$ rows. These choices make $j$ even and $qj=o(\sqrt r)$.

For short blocks, complementary exponent vectors near $(j/6,\dots,j/6)$ supply $\Omega(j^5)$ distinct pairs with fixed product and all exponents at most $j/2$. Since $j^5$ grows as $r^{9/4}$, it exceeds $PR=O(r^{2+1/100})$. For long blocks, complementary squarefree degree-$j$ monomials in $2j$ rows supply $\binom{2j}{j}/2$ pairs. Its growth as $4^j$ exceeds the same polynomial menu demand. Choose the actual menu monomials globally distinct across sites. This explains the apparently large menu reserve: it removes accidental equality of leading $x$-monomials across sites, rather than changing the shape of the selected tail.

Select at most $\lfloor c_h/(4jl)\rfloor$ packets at height $h$ until the number of sites first reaches $K$. The available site count is at least $U/(16qjl)-r^2>K$ for sufficiently large $r$ after fixing a large constant $C_0$ in $U_0=C_0r^{5/2}$. The last selected packet adds at most $r$ sites, giving $K\le P<K+r$. If $W=|\nu|$, then $2jP\le W\le4jqP=o(r^{5/2})$ and $W/r^2\to\infty$. The first estimate makes the determinant test family small enough; the second supplies donors in Lemma~\ref{lem:anchorlayout}. Because no height uses more than $c_h/(4jl)$ packets, $l$ copies of $\nu$ remove at most half the available columns at each height. This leaves a residual tail large enough for the block construction. The same choice of $C_0$ ensures $lD'\le8KU/U_0\le d/4$ when $U\le md\le\sqrt r\,d$. These are the only quantitative inputs to the local leading-term proof.

\subsection{Two explicit checks on the construction}

The anchor geometry can be seen without asymptotic constants. Consider the partition $\nu=(12,12,4)$ and suppose the third row has four unmarked boxes. Give those four boxes one label, and add four donor boxes from the right end of the first row, in columns $9,10,11,12$. Its capacity is eight, greater than the marked-label capacity six in the preceding example. The anchor monomial is $M_a=y_1^4y_3^4$. In a column numbered $9$ through $12$ the diagram has only two rows, so a $y_3$ cannot appear in one of the donor boxes after column alternation. All four $y_3$ factors are therefore forced into the third row, which exists only in columns $1$ through $4$. The $y_1$ factors occupy the donor boxes. This is the exact geometric reason for taking the \emph{rightmost} available donor boxes in Lemma~\ref{lem:anchorlayout}; merely finding enough unmarked area would not give the same forcing argument.

The determinant test can also be checked in a four-vertex model. In the displayed matrix below, the coefficients $z,x$ are scalar parameters and the entries are linear forms in $t,y_1,y_2,y_3$:
\[
 A=\begin{pmatrix}
 t&y_1&0&y_3\\
 0&t&y_2&0\\
 zy_2&0&t&0\\
 -xy_3&0&0&t
 \end{pmatrix},
 \qquad
 \det A=t^4+zty_1y_2^2+xt^2y_3^2.
\]
The three-cycle through vertices $1,2,3$ supplies the $z$ term. The two-cycle through vertices $1,4$ supplies the $x$ term; its minus sign is absorbed into the edge coefficient. Both cycles use vertex $1$, so no determinant permutation selects both. This shows concretely why a family with many coefficient parameters can remain an exact determinant, rather than only a limit of determinants. When fewer than $n$ vertices are used, extra diagonal $t$ entries raise the degree to $n$. The passage to the full orbit closure is needed only because the matrix entries are an arbitrary linear substitution of the $n^2$ generic matrix variables and that substitution may be singular.

There is a separate representation-theoretic check behind the label construction. In each column, alternating the initial basis vectors $e_0,\ldots,e_h$ gives the wedge $e_0\wedge\cdots\wedge e_h$. The upper unitriangular group fixes this wedge, while a diagonal matrix acts by the product of its first $h+1$ diagonal entries. Tensoring over all columns therefore gives the Young-diagram weight, and symmetrizing the $n$ positions of each repeated label makes a polynomial function on degree-$n$ forms. Appending singleton columns changes only the first-row weight. A nonzero evaluation on \eqref{eq:packedF} certifies that the constructed highest-weight function survives in the coordinate ring of $\Omega_n$. No assertion about a preferred copy inside an ambient isotypic component follows from this evaluation.

\subsection{An explicit menu and packet-budget calculation}

It is useful to separate two different combinatorial requirements on a menu. Fixed $\alpha\beta$ makes the number of marked positions in each row independent of the menu choice, which permits one common anchor layout. Global distinctness of all monomials makes the $x$-monomial in \eqref{eq:packedlead} identify each menu entry, which permits the product count. Neither property follows from the other.

In a six-row block, write $j=6v$ and fix the combined exponent vector $(2v,\dots,2v)$. Choose five integers $u_1,\dots,u_5$ with $|u_i|\le v/100$; put $u_6=-\sum_{i=1}^5u_i$ and
\[
 \alpha=\prod_{i=1}^6 y_i^{v+u_i},
 \qquad \beta=\prod_{i=1}^6 y_i^{v-u_i}.
\]
Both have degree $6v=j$ and product $\prod_i y_i^{2v}$. The sixth deviation satisfies $|u_6|\le v/20$, so all exponents lie below $j/2=3v$. Discard the zero vector and identify each deviation vector with its negative; this leaves a constant multiple of $v^5$, hence $\Omega(j^5)$, complementary unordered pairs. If $j$ is not divisible by six, distribute the remainder among the six central exponents and repeat the same bounded-deviation choice; the asymptotic count is unchanged. Selecting at most $PR$ pairs globally avoids reuse even when different packets have exactly the same six-row block.

In a long block, take $2j$ rows and fix the squarefree combined monomial $\prod_{i=1}^{2j}y_i$. Every $j$-element subset $A$ gives $\alpha=\prod_{i\in A}y_i$ and $\beta=\prod_{i\notin A}y_i$. Complementing $A$ interchanges the pair, so there are $\binom{2j}{j}/2$ unordered pairs. Each exponent is zero or one, safely below $j/2$. Because a block has its own row set, monomials from different blocks in one packet are automatically distinct; global selection handles reuse of that row set in other packets. With $j=2\lceil10\log r\rceil$, the elementary estimate $\binom{2j}{j}\ge4^j/(2j+1)$ shows that the supply grows faster than $r^{20}$, far beyond $PR=O(r^{2.01})$. Thus the menu requirements are simultaneously satisfiable for all sites.

Here is the packet-count calculation without hiding the floor losses. Let $c_h$ be the available number of columns of height $h$ in $\mu$. In either branch of the construction the eligible heights satisfy $\sum h c_h\ge U/2$, and each has $B_h\ge h/(2q)$. Selecting up to $\lfloor c_h/(4jl)\rfloor$ packets at each eligible height offers at least
\[
 \sum_h B_h\left\lfloor\frac{c_h}{4jl}\right\rfloor
 \ge \frac{1}{4jl}\sum_h B_h c_h-\sum_h B_h
 \ge \frac{U}{16qjl}-r^2
\]
sites. Here $\sum_hB_h\le r^2$ is deliberately coarse. Since $l\le U/U_0$ and $U_0=C_0r^{5/2}$, the leading term is at least $C_0r^{5/2}/(16qj)$; the condition $qj=o(\sqrt r)$ makes this exceed $K=100000r^2$ for large $r$. Stopping when the site count first reaches $K$ adds at most $r$ sites in the last packet. In the short branch a packet of height $h<q$ contributes area $2jh\le2jqB_h$; in the long branch $h\le2qB_h$ gives area $2jh\le4jqB_h$. Summing gives $2jP\le W\le4jqP$. In particular $W/r^2\to\infty$ while $W=o(r^{5/2})$. The first property provides the anchors and the second provides a size-$n$ determinant realization. This is why the same selected diagram works for both purposes.

\subsection{A concrete donor and a four-vertex determinant}

The anchor geometry can be checked in a small diagram. Let $\nu=(12,12,4)$ and suppose the third row has four unmarked boxes. Give those four boxes one label and add four donor boxes from the right end of the first row, in columns $9,10,11,12$. Its capacity is eight, greater than the marked-label capacity six in the preceding example. Its monomial is $M_a=y_1^4y_3^4$. In columns $9$ through $12$ the diagram has only two rows, so $y_3$ cannot appear in a donor box after column alternation. All four $y_3$ factors are forced into the third-row positions, and the $y_1$ factors then occupy the donor positions. This is why Lemma~\ref{lem:anchorlayout} takes the rightmost available donor boxes: an area count alone would not force the rows.

The cycle determinant is just as concrete. Let $t,y_1,y_2,y_3$ be form variables and $z,x$ scalar parameters. Then
\[
 A=\begin{pmatrix}
 t&y_1&0&y_3\\
 0&t&y_2&0\\
 zy_2&0&t&0\\
 -xy_3&0&0&t
 \end{pmatrix},
 \qquad
 \det A=t^4+zty_1y_2^2+xt^2y_3^2.
\]
The cycle through vertices $1,2,3$ supplies the $z$ term. The cycle through $1,4$ supplies the $x$ term, with its permutation sign absorbed by the negative edge coefficient. Both use vertex $1$, so no determinant permutation can select both. Extra diagonal $t$ entries raise the degree when fewer than $n$ vertices are used. Thus the polynomial family is an exact linear substitution of the generic determinant for each choice of its scalar parameters; singular substitutions lie in the full orbit closure.

Finally, the label contraction has the claimed highest weight for a direct reason. Alternating the initial basis vectors in a column gives $e_0\wedge\cdots\wedge e_h$, fixed by the upper unitriangular group and carrying the column's diagonal weight. Tensoring over the columns adds these weights. Symmetrizing the $n$ positions of each repeated label makes a polynomial function on degree-$n$ forms. Appending singleton columns changes only the first-row weight. The nonzero evaluation in Proposition~\ref{prop:packedlead} therefore certifies a highest-weight function of the claimed tail on $\Omega_n$.

\section{Full multiplicity comparison at determinant size of order \texorpdfstring{$m^5$}{m to the fifth power}}\label{sec:reppacked}

Over $\mathbb C$ let $\Omega_n$ be the affine determinant orbit closure in the space of degree-$n$ forms in $n^2$ variables, and let $Z$ be the orbit closure of any single $L^{n-m}f$ with $L$ linear and $f$ of degree $m$ using at most $r$ variables. The coordinate-ring multiplicity of polynomial weight $\lambda\vdash nd$ in degree $d$ is denoted $M_X(\lambda)$ for a cone $X$, with conventions as in \hyperref[sec:repweights]{the occurrence proof}.

\begin{theorem}\label{thm:reppacked}
There is an absolute $C$ such that if $m\ge1$, $r\ge m^2$ and $n\ge C r^{5/2}$ then
\[
                 M_Z(\lambda)\le M_{\Omega_n}(\lambda)
\]
in every degree and partition. This includes the permanent at $n\ge C m^5$, with either internal or external padding. The result concerns multiplicity inequalities on the full closures. It does not preclude individual equations or distinguish particular copies inside an isotypic component.
\end{theorem}

The main construction encodes many independent choices inside a single highest-weight polynomial. Some labels force prescribed rows of the alternating columns. The remaining positions occur in groups where a permutation of labels can contribute only if it is repeated an even number of times. This allows many choices in parallel without sign cancellation.

We can assume $r$ sufficiently large by increasing $C$. Indeed in the bounded range one may use the bound of \hyperref[sec:repmultiplicity]{the elementary multiplicity proof} with enlarged auxiliary dimension and the same fixed forms.

If $L^{n-m}f$ is the zero form, its orbit closure is a point. Its coordinate ring has only the trivial degree-zero representation, so the comparison is immediate. We may therefore assume the padded form is nonzero in the argument below.

\subsection{A cutoff ignoring five transverse directions}\label{sec:reppacked-1}

Assume $M_Z(\lambda)>0$. By the column argument of \hyperref[sec:repweights]{the occurrence proof}, the tail $\mu=(\lambda_2,\lambda_3,\ldots)$ has at most $r$ rows and area $S\le md$. Use variables $t,y_1,\ldots,y_r$. Write $c_h$ for the number of columns of height $h$ in $\mu$ and put
\[
 U=\sum_{i>5}\mu_i=\sum_{h\ge6}(h-5)c_h .
\]
For evaluating highest-weight polynomials on $Z$ it suffices to use padded forms with $L=t$. Indeed a general linear substitution gives $L$ a nonzero $t$ coefficient, the shear $t\mapsto t+\ell(y)$ removes the other terms without changing the evaluation, and one can absorb the scalar into $f$. Variables beyond these $r+1$ do not enter the polynomial by its weight.

We claim the desired comparison if
\[
                     \binom{m+5}{5}+U\le n.                  \tag{F1}
\]
Suppose an ambient highest-weight polynomial is nonzero on $Z$. Substitute $t^{n-m}F$ with $F$ a completely general degree-$m$ form in these variables. Some coefficient monomial in the result has nonzero coefficient. Retain all coefficients involving only $t,y_1,\dots,y_5$ and, among the others, just those of the chosen monomial. The result is still nonzero somewhere, and we may take the leading coefficient to be one by homogeneity.

Every such specialization is a size-$n$ determinant. Use a rooted tree with one vertex for every monomial of degree at most $m$ in $y_1,\ldots,y_5$, rooted at $1$, choosing as parent the monomial obtained by removing one factor. Direct the edges away from the root, labeled by that factor. For a retained monomial involving later variables, start at its first-five part and append a private path labeled by its later factors. These appended paths require at most $U$ vertices by the weight of the chosen coefficient monomial. To include any nonconstant transverse monomial in the form, close the path from the root by using its \textbf{last factor on the return edge}. More explicitly, use the parent of its final vertex as the tail of an edge to the root, labeled by the last factor times the desired signed coefficient. For paths of length one this is a loop. Sum parallel entries and add $t$ to every diagonal. Every directed cycle other than the diagonal $t$ terms passes through the root, follows the unique tree path and returns by one of the added edges. Thus the determinant gives exactly the desired coefficients, using sign $(-1)^{j-1}$ for length $j$ and padding with $t$ entries up to size $n$. This proves the claim by inclusion of restriction kernels on the ambient highest-weight space.

Here is a small instance of the cutoff determinant. Retain the monomials
$y_1$, $y_1y_2$, $y_1y_2y_3$, and $y_1y_2z$, where $z=y_6$ is a later
direction. The first-five prefix tree has vertices $1,y_1,y_1y_2$.
The hypothetical final vertices $y_1y_2y_3$ and $y_1y_2z$ are not needed
as matrix indices: their last factors label return edges from the common
parent $y_1y_2$ to the root. In the ordered basis $(1,y_1,y_1y_2)$ use
\begin{equation}\label{eq:cutoff-matrix}
A=\begin{pmatrix}
t+a y_1 & y_1 & 0\\
-b y_2 & t & y_2\\
c y_3+d z & 0 & t
\end{pmatrix}.
\end{equation}
The diagonal loop at the root supplies $a y_1$; the two-cycle gives
$b t y_1y_2$ after its negative permutation sign; and the two
three-cycles give the terms with coefficients $c$ and $d$. Direct
expansion therefore yields
\[
\det A=t^3+a t^2y_1+b t y_1y_2+c y_1y_2y_3+d y_1y_2z.
\]
Figure~\ref{fig:cutoff-tree} shows the shared prefixes and return edges.
In the general construction, prefixes in the first five directions are
shared, whereas later-direction suffixes can be assigned private paths.
The count $\binom{m+5}{5}+U$ permits even the final conceptual endpoint
of each path, so the displayed matrix illustrates a slightly more
 economical realization. Padding by extra diagonal $t$ entries multiplies
the determinant by a power of $t$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,node distance=20mm and 25mm,
  every node/.style={draw,rounded corners,inner sep=3pt,font=\small}]
\node (o) {$1$};
\node (u) [right=of o] {$y_1$};
\node (v) [right=of u] {$y_1y_2$};
\draw[->] (o)--node[above,draw=none] {$y_1$}(u);
\draw[->] (u)--node[above,draw=none] {$y_2$}(v);
\draw[->,bend left=35] (u) to node[below,draw=none] {$-b y_2$}(o);
\draw[->,bend right=53] (v) to node[above,draw=none] {$c y_3+d z$}(o);
\draw[->] (o) to[loop left,min distance=8mm,looseness=8] node[left,draw=none] {$a y_1$} (o);
\end{tikzpicture}
\caption{The prefix tree and signed return edges for
Equation~\eqref{eq:cutoff-matrix}. The $z$ edge is the later-direction
contribution.}\label{fig:cutoff-tree}
\end{figure}

\subsection{Two upper bounds in one estimate}\label{sec:reppacked-2}

Otherwise assume $U>U_0=C_0 r^{5/2}$ with $C_0$ a sufficiently large fixed constant, taking $C$ in the theorem large enough by (F1). We use
\[
          M_Z(\lambda)\le (S+1)^{20r}(U+1)^{4r^2}.          \tag{F2}
\]

Indeed on the slice $L=t$, the form $F$ varies by at most $r$ substitutions of linear forms in $r+1$ variables into a single $f$. Remove the common power $\max(0,d-S)$ of the leading coefficient from all coefficient monomials since at most $S$ factors can use transverse variables. The remaining factors involving only $t,y_1,\ldots,y_5$ give polynomials of degree at most $mS$ in at most $6r$ substitution parameters. The other factors number at most $U$, giving degree at most $mU$ in at most $r(r+1)$ parameters. Bounding the span of products by the product of the two dimensions proves (F2), since $m\le U\le S$.

\subsubsection{When the first five rows dominate}

Suppose $S+1>(U+1)^r$. The upper bound is at most $(S+1)^{24r}$. Since $\sum_{h\ge6}h c_h\le6U$, some $h\le5$ satisfies $c_h\ge S/30$ for large $r$. Use $k=100r$ algebraically independent rectangular-tail functions of height $h$ on a determinant family with leading coefficient one. Their total widths and total degrees are $O(r^2)$. For $h=1$ this follows from the even widths $2,\ldots,2k$ in \hyperref[sec:repmultiplicity]{the elementary proof}. For $2\le h\le5$ use \hyperref[sec:repsharper]{the short basis construction} with $k$ functions and monomial degrees at most $7+k$, using $O(k^2)$ vertices. These estimates fit in size $n$.

Take all products with exponents from zero through $\lfloor\sqrt S\rfloor$. Their total widths and degrees are $O(r^2\sqrt S)$, less than $c_h/2$ and $d/4$ respectively for large $r$ since $S+1>(U+1)^r$. Pigeonholing total width gives more than $(S+1)^{24r}$ products of identical tail. Bring them to one degree by the leading coefficient, preserving independence on the test family. The remaining tail after removing these columns has area at least $S/2$. By the group construction of \hyperref[sec:repweights]{the occurrence proof} realize it in degree at most $3S/r\le d/4$ for large $r$. Multiply by this fixed nonzero highest-weight function, then by a common power of the leading coefficient to reach degree $d$. Irreducibility preserves independence. This finishes the case.

Henceforth $S+1\le(U+1)^r$. It suffices by (F2) to construct more than $(U+1)^{24r^2}$ independent functions of the required weight.

\subsection{Placing the columns}\label{sec:reppacked-3}

Set
\[
 K=100000\,r^2,\quad R=\lfloor r^{1/100}\rfloor,\quad
 l=\lfloor U/U_0\rfloor,\quad
 j_0=2\lceil10\log r\rceil,\quad q=2j_0 .
\]
Use natural logarithms. A packet consists of $2j$ columns of equal height $h$ in the tail, in two consecutive groups of $j$ columns. The even integer $j$ will be common to all selected packets. Each packet has $B_h$ choices of position, called blocks, each a disjoint set of row indices within that packet.

\begin{itemize}
\item If $\sum_{6\le h<q} h c_h\ge U/2$, use just these heights, take $j=6\lceil r^{9/20}\rceil$, and let $B_h=1$ with block the first six rows.
\item Otherwise $\sum_{h\ge q} h c_h\ge U/2$. Use these heights, $j=j_0$, and $B_h=\lfloor h/q\rfloor$, taking the first $B_h$ consecutive blocks of $q$ rows starting with row one.
\end{itemize}

Select at most $\lfloor c_h/(4jl)\rfloor$ packets per permitted height until the total number $P$ of pairs (packet, block) first reaches $K$. Thus $K\le P<K+r$. Indeed in either case $B_h\ge h/(2q)$, so the capacity is at least
\[
                 \frac{U}{16qjl}-r^2>K
\]
for large $r$. Here $qj=o(\sqrt r)$. The selected columns form a diagram $\nu$. Even $l$ copies of it use at most half the available columns at each height. Its area $W$ obeys
\[
                  2jP\le W\le4jqP=o(r^{5/2}),
                  \qquad W/r^2\longrightarrow\infty.
\]

\subsection{Varying entries with fixed row counts}\label{sec:reppacked-4}

For every pair (packet, block) choose a menu of $R$ pairs $(\alpha,\beta)$ of monomials of degree $j$ in the rows of that block. The product $\alpha\beta$ is fixed throughout the menu. All monomials used in all menus are distinct, and no row occurs more than $j/2$ times in a monomial.

In the six-row case take exponent vectors $\alpha$ summing to $j$ near $(j/6,\ldots,j/6)$, with $\beta_i=j/3-\alpha_i$. There are $\Omega(j^5)$ disjoint complementary pairs by varying the first five coordinates independently within $j/100$ of the center, deleting the fixed point and pairing complements. In the other case take complementary squarefree monomials of degree $j$ in $2j$ rows. There are $\binom{2j}{j}/2$ choices per block. Both counts exceed $PR$ for large $r$, even if every packet uses the same block.

Choose one menu entry at each pair (packet, block). In each of the first $j$ columns of its packet mark one position in that block so the marked rows give the multiset $\alpha$. In the last $j$ columns do the same for $\beta$. Thus every column of height $h$ has $B_h$ marked positions. In each half-packet use $B_h$ fresh labels, each assigned one marked position per column, with each label staying in its block. Each such label has capacity $j$, meaning its number of positions in the tail. The numbers $A_i$ of unmarked positions per row are independent of all choices, and $A_i\ge\nu_i/2$ because no row is marked more than half the time in any packet reaching it.

\subsubsection{Forcing the unmarked positions}

Assign anchor labels to all unmarked positions, with distinct capacities greater than $j$, independent of menu choices. A label will either be confined to one row or use two rows, the positions in the earlier row being in columns too short to reach the later row.

For each row with $0<A_i<40r$, give its unmarked positions one label and raise its capacity to a distinct integer in $[41r,42r]$ using unmarked positions from one row still having at least $200r$ available. Such a row exists at every step since $\sum A_i\ge W/2\gg r^2$ with ratio tending to infinity, and these operations use at most $42r^2$ positions. Take the rightmost available positions of the donor. They lie beyond the short row since $\nu_i\le 2A_i<80r$. Each remaining nonempty row has a count $a\ge40r$. Split it into two groups of distinct capacities $b,a-b\ge r$ avoiding all earlier capacities. At most $4r+1$ of the candidate integers are forbidden because there are at most $2r$ anchor labels altogether. These capacities exceed $j$ for large $r$.

Add a top box above each column, using fresh labels in groups of at most $j-1$ boxes each. Thus at most $4P+1$ top labels are needed. The total number $D'$ of labels (including $2P$ marked labels and all anchors) is at most $8K$ for large $r$. Append singleton columns on the right to bring each label to exactly $n$ occurrences, possible since $W<n$. As in \hyperref[sec:repweights]{the occurrence proof}, alternate each column on the initial basis segment of its height, and contract according to these labels with $D'$ copies of the same degree-$n$ symmetric tensor. This gives a highest-weight polynomial with tail $\nu$ if nonzero.

\subsection{A common family of determinants}\label{sec:reppacked-5}

For each anchor $a$ of capacity $b_a$ let $M_a$ be the product of the variables of its rows, with one factor per position. This monomial is independent of menu choices. Use
\[
 F=t^n+\sum_a z_a t^{n-b_a} M_a
       +t^{n-j}\sum_\gamma x_\gamma\gamma ,
\]
where $\gamma$ runs over all monomials in the menus, with independent coefficients. The cycle construction in \hyperref[sec:repweights]{the occurrence proof} uses at most
\[
                    1+W+2jPR=o(r^{5/2})
\]
vertices since $j=O(r^{9/20})$ and $R\le r^{1/100}$. Thus this whole family lies in $\Omega_n$.

In each highest-weight polynomial evaluated on this family, order the variables $z_a$ lexicographically by decreasing capacity. The largest possible exponent vector is bounded above lexicographically by the all-ones vector. Indeed singleton columns supply only $t$. Only the largest-capacity anchor can receive the corresponding transverse degree, and once assigned it is full. Continue in decreasing order. For the all-ones coefficient the anchors therefore receive exactly their assigned terms. Each short-row variable of such a term must go into the positions in its short row, since the additional positions lie in columns too short. All remaining anchor positions also receive their assigned row variable. Top labels must take pure $t$, having capacity less than $j$. Each marked label must therefore take a degree-$j$ transverse term.

Each degree-$j$ monomial of the test family is supported in a single block. Within any half-packet the same marked labels occur in all $j$ columns, with exactly one remaining position per block per column. Hence the assignment of labels to blocks is a permutation repeated in every column. Relative to the assigned row order its total sign is the sign of that permutation raised to $j$, which is positive. The assignment within each block is then forced. The identity assignments contribute, so the coefficient of $\prod_a z_a$ is a nonzero scalar times
\[
                     \prod_{\text{packet, block}} x_\alpha x_\beta.
\]
Factors from normalizing symmetric tensors are positive rationals. This proves the asserted leading term without cancellation.

Take products of $l$ of these highest-weight polynomials. For each pair (packet, block) the multiset of $l$ menu selections can be prescribed independently, simply by distributing its selections across the factors. Different such lists give different leading coefficient monomials, by disjointness. All products use the same top exponent in the $z_a$. Taking one per list gives at least
\[
                  \binom{l+R-1}{l}^{P}
\]
linearly independent functions on $\Omega_n$. This is greater than $(U+1)^{24r^2}$ for sufficiently large $r$. Indeed the binomial coefficient is at least both $R$ and $l+1$, so its logarithm is at least $(0.009\log r+\log(l+1))/2$. Also $\log(U+1)\le 3\log r+\log(l+1)$ for large $r$ with $C_0$ fixed.

\subsection{Restoring the requested weight}\label{sec:reppacked-6}

The products have degree
\[
                 lD'\le 8K U/U_0\le d/4
\]
for $C_0$ sufficiently large since $U\le md\le\sqrt r\,d$. Remove the used columns from $\mu$. At least $S/2$ boxes remain, more than $161r^2$ for large $r$. The block construction of \hyperref[sec:repweights]{the occurrence proof} realizes this remaining tail in degree at most $3S/r\le d/4$. Multiply by the corresponding function and then by the leading coefficient to bring the total degree to $d$. These common multipliers preserve independence in the domain $\mathbb C[\Omega_n]$. The resulting highest weight is $\lambda$ since the degree and tail agree. This proves the theorem.

\section{Families of padded forms at the fifth-power threshold}\label{sec:reppackedfamilies}

Use \hyperref[sec:reppacked]{the packet construction}, including its notation $S,U,c_h$. Its multiplicity comparison at $n\ge C r^{5/2}$, $m^2\le r$, holds unchanged for any invariant closed cone $Z$ of padded forms as there, under the following size condition. Let $Z'$ be the closure of the restrictions to the first $r+1$ variables. Suppose
\[
                \dim \mathbb C[Z']_j\le(j+1)^{4r^2}
                \qquad (j\ge n).
\]

Indeed the restriction argument for small $U$ applies to every member simultaneously since its determinant family does not depend on the form being tested. For $U>C_0 r^{5/2}$ we can assume $S>n$, since for $S\le n$ the \hyperref[sec:repweights]{trace argument} already gives entire ambient multiplicity. Removing the common power of the leading coefficient as in \hyperref[sec:repsharper]{the short basis bound} gives
\[
                    M_Z(\lambda)\le(S+1)^{4r^2}.
\]
If $S+1\le(U+1)^2$, the main packet argument exceeds this bound without modification.

Otherwise $S+1>(U+1)^2$, so $S=\Omega(r^5)$ and some $h\le5$ has $c_h\ge S/30$. Use $K=100r^2$ algebraically independent functions of rectangular tail height $h$ on a determinant family with leading coefficient one. We record why these fit despite the larger number of functions.

\begin{itemize}
\item For $h=1$ use the $K$ even widths through $2K$ from \hyperref[sec:repmultiplicity]{the elementary multiplicity argument}. The binary test forms with those coefficients independent are determinants on $2K+1$ vertices by the rooted tree construction in \hyperref[sec:reppacked]{five-direction cutoff construction}, taking the single-variable path.
\item For $2\le h\le5$ use the word basis and evaluations from \hyperref[sec:repsharper]{the short basis bound}, choosing $K$ monomials of degrees $7$ through $b=O(K^{1/h})$. There are sufficiently many by the fixed-dimensional binomial count. The entire test family with unrestricted coefficients of degrees at most $b$ in the transverse directions uses $O(b^h)=O(K)$ vertices by the same tree construction. The determinant denominators there are cleared with exponent $O(b)$ per function since $h$ is bounded, giving widths and degrees $O(b)$.
\end{itemize}

Thus total widths and total degrees are $O(K^2)=O(r^4)$ in all cases. Take products with exponents through $\lfloor S^{1/10}\rfloor$. Their widths and degrees are $O(r^4 S^{1/10})$, less than $c_h/2$ and $d/4$ for sufficiently large $C_0$, since $d\ge S/\sqrt r$ and $S+1>(C_0 r^{5/2}+1)^2$. Pigeonholing widths gives more than $(S+1)^{4r^2}$ independent monomials of a common tail. Complete the weight by the \hyperref[sec:reppacked-6]{weight-restoration argument}.

For bounded $r$ the family statement follows by the small-dimension adjustment in \hyperref[sec:repsharper]{the short basis bound}, taking its auxiliary dimension at least $16m$. If enlarging the dimension for its constructions, one keeps the original upper bound on restrictions to the original $r+1$ variables. This completes the proof.

\section{Simultaneous comparison for parameterized families}
\label{sec:templates}
The Hilbert bound of Section~\ref{sec:reppackedfamilies} can be
checked before one knows any equations of the family. We give two
ways to do this. The first allows a discrete choice followed by a
polynomial parameterization. The second uses several independent
copies of a fixed form and permits the number of essential variables
to increase. This distinction matters because taking the sum of two
cones can increase multiplicities even if each cone separately satisfies
a comparison.

\subsection{A parameter count with the padding kept separate}
For $m^2\le r$ and $n\ge Cr^{5/2}$ write $W=\mathbb C^{r+1}$.
A template will mean a polynomial map
\[
           F_i\colon \mathbb A^{p_i}\longrightarrow
                 \operatorname{Sym}^m((\mathbb C^r)^*).
\]
Its degree is the maximum total parameter degree of its coefficients.
Let $Z$ be the closure of all forms
\[
        L^{n-m} F_i(z)(B x),\qquad
        B\colon \mathbb C^{n^2}\to\mathbb C^r
\]
with arbitrary $L,B,z$ and a choice among $T$ templates. This is a
closed invariant cone. Indeed the sets in the union are stable under
change of variables, and arbitrary scalars can be absorbed in $L$
since we can and do take $n>m$. The essential-variable bound on the
degree-$m$ factor persists under closure. To see the latter point,
parameterize the supporting spaces by a Grassmannian and the padding
line by a projective space. Projectivizing the degree-$m$ factor
in the associated vector bundle gives a projective parameter space
mapping onto the full locus of projective padded forms with this
support bound. Its image is closed, and taking the cone adds the origin.

\begin{proposition}\label{prop:manytemplates}
Suppose $r\ge4$, $T\le(n+1)^{r^2}$, and every template has at most
$\lfloor r^2/2\rfloor$ parameters and degree at most $n^2$.
For an absolute choice of $C$, the full multiplicity comparison
$M_Z(\lambda)\le M_{\Omega_n}(\lambda)$ holds in all degrees.
\end{proposition}
\begin{proof}
When restricting to $W$, only the $r+1$ coefficients of the restricted
$L$ and the $r(r+1)$ entries of $B|_W$ remain, in addition to $z$.
Every such choice extends to the ambient space. Polynomial pullback
injects the degree-$j$ coordinate functions of the restricted closure
into the direct sum of the parameter polynomial spaces for all the
templates. Indeed a function in the kernel vanishes on the union of
the images and hence on its closure. Restriction of the original
closure gives the same result after taking the closure again, by
continuity.

The three groups of parameters have degrees $(n-m)j$, $mj$ and at
most $n^2j$, respectively. In particular the parameter degree of $F_i$
is charged only to the third group. Write $p=\lfloor r^2/2\rfloor$.
Counting monomials, and using spaces of bounded total degree even for
the homogeneous factors, gives
\begin{align*}
 H_{Z'}(j)&\le T
 \binom{(n-m)j+r+1}{r+1}
 \binom{mj+r(r+1)}{r(r+1)}
 \binom{n^2j+p}{p}.
\end{align*}
For $a\ge1$, $\binom{D+a}{a}\le(D+1)^a$, since each exponent lies
between $0$ and $D$. For the middle group a sharper count matters.
The inequality
$\binom{D+a}{a}\le [e(1+D/a)]^a$ follows from $a!\ge(a/e)^a$.
For $a=r(r+1)$ and $m\le\sqrt r$ we have
$em/a\le 2e/20<1/2$ when $r\ge4$. Hence
$e(1+mj/a)\le j+1$ when $j\ge4$.
For $j\ge n$ the first group costs at most $(j+1)^{2(r+1)}$,
and the last at most $(j+1)^{3p}$. Thus the total exponent needed is
\[
     r^2+2(r+1)+r(r+1)+3\lfloor r^2/2\rfloor
     \le 4r^2\qquad (r\ge7).
\]
For $4\le r\le6$ apply the comparison at an enlarged auxiliary support bound
$R=2r$ in these finitely many cases. The hypothesis on $n$ is preserved
by increasing $C$ by $2^{5/2}$, the templates extend by unused variables,
and the inequalities on $T,p$ are only relaxed. The case $R\ge7$
just proved applies. This proves the assertion.
\end{proof}

\subsection{Sums with independently moving supports}
Fix $g$ a degree-$m$ form on $k$ variables. For $q\ge1$ consider the
padded family whose unpadded members are limits of
\[
                    \sum_{\nu=1}^q g(B_\nu x)
\]
with the $B_\nu$ chosen independently. One can use the single form
$g^{\oplus q}$ on $qk$ variables, so the single-orbit theorem already
applies at $r\ge\max(m^2,qk)$. A more useful case allows the summands
themselves to vary. Let $\mathcal D$ be a finite collection of degree-$m$
forms in $k$ variables, and choose $g_\nu\in\mathcal D$ separately for
each summand. Then
\[
     qk\le r,\qquad |\mathcal D|^q\le(n+1)^{r^2}
\]
suffice, by using one constant template for each ordered tuple.
The conclusion concerns the coordinate ring of the entire closed union.
An inequality for each summand or even each ordered tuple individually
would give only a bound by a sum of multiplicities.

For continuous variation, suppose the coefficients of each $g_\nu$
are polynomials of degree at most $n^2$ in $p_0$ parameters. Taking
disjoint blocks of variables and independent parameters gives the
same conclusion provided $qk\le r$ and $q p_0\le\lfloor r^2/2\rfloor$.
For example take $m\ge4$, $k=m$, $q=m$, $r=m^2$ and let each summand
be an arbitrary linear combination of at most $\lfloor m^3/2\rfloor$
fixed degree-$m$ monomials. The support lists may differ between
summands. The number of parameters is at most $m^4/2$, and the
maps assembling the templates are linear. The resulting comparison
holds with determinant size $O(m^5)$ chosen above the stated threshold,
uniformly over the coefficients and linear substitutions.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
 bx/.style={draw=blue!60!black,rounded corners,align=center,fill=blue!3,inner sep=5pt}]
\node[bx] (x) at (0,0) {input $x$};
\node[bx] (a) at (3,1.25) {$B_1 x$};
\node[bx] (b) at (3,0) {$B_2 x$};
\node[bx] (c) at (3,-1.25) {$B_3 x$};
\node[bx] (d) at (6,1.25) {$g_1(z_1)$};
\node[bx] (e) at (6,0) {$g_2(z_2)$};
\node[bx] (f) at (6,-1.25) {$g_3(z_3)$};
\node[bx] (s) at (8.4,0) {$\sum$};
\node[bx] (p) at (11.1,0) {$\times\, L^{n-m}$};
\foreach \i/\j in {a/d,b/e,c/f}{
 \draw[->] (x)--(\i);
 \draw[->] (\i)--(\j);
 \draw[->] (\j)--(s);}
\draw[->] (s)--(p);
\draw[->,dashed] (x.south) |- (0,-2.25) -| (p.south)
 node[pos=.23,below] {common linear form $L(x)$};
\end{tikzpicture}
\caption{Three independently parameterized summands. Stacking the $B_\nu$
gives one substitution matrix. The three parameter lists enter before
addition, while a single padding factor is shared. These are the three
groups counted separately in Proposition~\ref{prop:manytemplates}.}
\end{figure}

\subsection{Why the count has a lower cutoff}
The factor $T$ was absorbed using $j\ge n$. For example a finite union
of many lines through the origin can have a degree-one Hilbert function
as large as the dimension of its linear span. An estimate that ignores
the number of components in small degree would require a separate reason.
Here the comparison uses direct determinant realizations or the trace
calculation before invoking the large-degree Hilbert bound. Moreover $j$
in that bound need not be the coefficient degree $d$ of the original
highest-weight function. It is the degree used after removing common
leading coefficients, and can be raised to the required degree by
multiplication by a leading coefficient on a dense chart. This order of
operations explains why a family count available only above $n$ can
nevertheless give a comparison in every $d$.

\section{Consequences and limits}\label{sec:consequences}
The final padded comparison is uniform in the coefficient degree. Thus increasing the degree of a proposed highest-weight obstruction does not evade Theorem~\ref{thm:packedmain} once its size hypothesis is met. The proof gives a numerical multiplicity statement, not an identity of ideals. In particular, it leaves open the possibility that one specific vector in a common isotypic representation vanishes on the determinant closure but survives on the padded orbit closure.

The unpadded powering comparison likewise concerns dimensions. Diagonal specialization of a matrix power transfers the constructed lower multiplicities in the stated direction; it does not identify orbit closures. Family statements require the uniform Hilbert-function hypotheses stated in their proofs. A count of parameter choices alone does not supply those hypotheses.

\end{document}